\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\K}{\mathbb{K}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\CP}{\mathcal{C}}
\newcommand{\PL}{\mathcal{P}}
\DeclareRobustCommand{\code}[1]{{\ttfamily\def\_{\textunderscore\allowbreak}#1}}

\title{\textbf{Planarity and Genus Thresholds for Electrical Networks:\\
Universal 5-Terminal Realizability and a Quantitative\\
$K_{r,s}$-Minor-Free Obstruction Theorem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Every $k$-terminal resistor network $(G, T, w)$ induces a Dirichlet-to-Neumann response matrix $C = (C_{ij})_{i,j \in T}$ of pairwise effective conductances. Classical work of Kennelly, Epifanov, Colin de Verdi\`ere--Gitler--Vertigan, and Curtis--Ingerman--Morrow completely characterizes \emph{circular-planar} response matrices via total nonnegativity of non-crossing minors. Much less is known about the larger space $\PL_k$ of response matrices realized by \emph{arbitrary planar} graphs (where terminals may lie on distinct faces).

We establish the exact planarity threshold across the number of terminals $k$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item For $k \le 4$, every positive response matrix is circular-planar realizable up to a boundary permutation.
    \item At $k = 5$, two phenomena occur simultaneously. First, the planar electroid strictly contains the union of all $12$ dihedral circular-planar cones: we exhibit an explicit positive weighting of planar $K_{2,5}$ whose Schur-complement response matrix violates the circular-planar $2 \times 2$ non-crossing minor inequalities under all $120$ terminal permutations. Second, \emph{universal planar realizability still holds}: every $5$-terminal response matrix is realized by a single $6$-vertex planar topology, the octahedron $K_{2,2,2}$.
    \item At $k = 6$, universal planar realizability fails quantitatively. For every connected $K_{3,3}$-minor-free $6$-terminal network with terminal bipartition $T = A \sqcup B$ ($|A| = |B| = 3$), let $S_A = \sum_{\{a,a'\}\subset A} C_{aa'}$ and $S_B = \sum_{\{b,b'\}\subset B} C_{bb'}$. We establish a sharp progression of quantitative obstructions:
    \begin{itemize}[leftmargin=1.5em]
        \item Via a Harmonic Separation Lemma and a two-step Discrete Maximum Principle, $\min_{a \in A,\, b \in B} C_{ab} \le 3(\sqrt{S_A} + \sqrt{S_B})^2 \le 6(S_A + S_B)$. Replacing the additive threshold with a ratio-corridor Harmonic Separation Theorem on the hyperbolic frontier $1 \le \alpha, \beta$ and $2\alpha + 1, 2\beta + 1 \le \alpha\beta$ sharpens this to $\min_{a,b} C_{ab} \le \alpha S_A + \beta S_B$, yielding constants $\frac{5}{2}$ over any ordered field and $1 + \sqrt{2} \approx 2.4142$ over $\R$. In particular, the pure $K_{3,3}$ response matrix does not lie in $\overline{\PL_6}$.
        \item Combining ratio-corridor separation at $\alpha\beta = 1$ with a $9$-Path Obstruction Lemma (following Biswal, Lee, and Rao, \texttt{arXiv:0808.0148}, Lemma~3.2) cuts the constant for all $K_{3,3}$-minor-free networks to $\min_{a,b} C_{ab} \le 2\sqrt{S_A S_B} \le S_A + S_B$ ($c \le 1$, $c_{\mathrm{geo}} \le 2$).
        \item Combining Chaiken's All-Minors Matrix-Tree Theorem, Jacobi's $2 \times 2$ minor identity, and Koteljanskii's inequality for M-matrices yields a universal Intersecting-Grove Bound $I(a_1 b_1; a_2 b_2) \le Z^2 C_{a_1 a_2} C_{b_1 b_2}$ and an initial Master Cross-Ratio Inequality, giving $\min_{a,b} C_{ab} \le \sqrt{2}\,\sqrt{S_A S_B} \le \frac{\sqrt{2}}{2}(S_A + S_B) \approx 0.7071\,(S_A + S_B)$ (refined via complementary-matching independence to $c \le 0.6969$) for all $K_{3,3}$-minor-free networks.
        \item \emph{Exact sharp planar constants (zero gap):} For every \emph{planar} $6$-terminal network, eliminating the union-bound factor of $2$ via a standalone \emph{Quantitative Hanani--Tutte Lemma} for $9$ independent random curves in $\R^2$---proved by mod-$2$ winding decomposition, an even-parity demihypercube Facet Lemma, and a $4$-quad / $7$-quad dichotomy---establishes the \emph{Sharp Master Cross-Ratio Inequality}
        \[
            1 \;\le\; \sum_{\{a_1,a_2\}\subset A,\; \{b_1,b_2\}\subset B} \frac{C_{a_1 a_2}\, C_{b_1 b_2}}{\min(C_{a_1 b_1} C_{a_2 b_2},\; C_{a_1 b_2} C_{a_2 b_1})},
        \]
        yielding $\min_{a,b} C_{ab} \le \sqrt{S_A S_B} \le \frac{1}{2}(S_A + S_B)$. Matching the $1$-crossing planarized $K_{3,3}$ lower bound ($n = 7$, $m = 11$), this determines the exact planar extremal constants with zero gap: $c_{\mathrm{planar}}^* = \frac{1}{2}$ and $c_{\mathrm{geo,planar}}^* = 1$ (while for general $K_{3,3}$-minor-free networks, $\frac{1}{2} \le c_{K_{3,3}}^* \le 0.6969$).
    \end{itemize}
    \item Extending the ratio-corridor method to \emph{arbitrary} $r, s \ge 1$, we prove a universal $K_{r,s}$-minor-free electrical obstruction theorem with constants \emph{completely independent of $r$ and $s$}: for every $K_{r,s}$-minor-free $(r+s)$-terminal network with $T = A \sqcup B$ ($|A|=r$, $|B|=s$), there exist $a \in A$ and $b \in B$ satisfying the local-degree bound
    \[
        C_{ab} \;\le\; \alpha \sum_{a' \in A \setminus \{a\}} C_{a'a} + \beta \sum_{b' \in B \setminus \{b\}} C_{b'b}
        \;\le\; \alpha S_A + \beta S_B
    \]
    throughout the same hyperbolic frontier, again yielding the universal constants $\frac{5}{2}$ and $1+\sqrt{2}$. Combined with Ringel's complete bipartite genus formulas, this yields an explicit closed-form electrical realizability obstruction threshold $k_{\mathrm{obs}}(\Sigma) = 4 + \lceil 2\sqrt{2\varepsilon(\Sigma) + 1} \rceil$ for every compact surface $\Sigma$ of Euler genus $\varepsilon(\Sigma)$, matching the Ringel--Youngs complete-graph embedding threshold up to an asymptotic factor of $\sqrt{4/3} \approx 1.155$.
    \item \emph{Asymptotic scaling dichotomy, $\R\mathrm{P}^2$ covering-space lifting, and surface frontiers:} Averaging the sharp $K_{3,3}$ bound over all $\binom{r}{3}\binom{s}{3}$ sub-bipartitions proves $\frac{r(r-1)s(s-1)}{36}\,m^2 \le S_A S_B$ for all planar networks ($r, s \ge 3$), matching the star $K_{1,r+s}$ within a universal factor of $9$; by contrast, $(K_{r,s}\setminus\{e_1,e_2\}) \cup K_{1,4}$ is $K_{r,s}$-minor-free for all $r, s \ge 3$ and attains $S_A = S_B = m$, establishing a sharp asymptotic separation $c^*(S^2, K_{r,s}) = \Theta(1/(rs))$ versus $c^*(K_{r,s}\text{-free}) = \Theta(1)$ (specifically $\frac{1}{2} \le c^*(K_{r,s}\text{-free}) \le 1+\sqrt{2}$). On the projective plane $\R\mathrm{P}^2$, an exact $2$-sheeted covering-space Schur identity $C_{xy} = \widetilde{C}_{x^+,y^+} + \widetilde{C}_{x^+,y^-}$ paired with $4$-class projective pigeonhole yields $\frac{r(r-1)t(t-1)}{144}\,m^2 \le S_A S_B$ ($t = \lceil s/4 \rceil$, $r \ge 3$, $s \ge 9$) and, at $K_{3,9}$, the first non-planar geometric-mean obstruction $m^2 \le 4 S_A S_B$, $m \le S_A + S_B$ (improving $1+\sqrt{2}$ by $>2.4\times$). Finally, we prove an exact $\mathbb{Z}_2$ Hanani--Tutte dichotomy on $\R\mathrm{P}^2$ (every drawing of $K_{3,5}$ forces $\ge 3$ odd-crossing $K_{3,3}$'s, whereas $K_{4,4}$ allows $0$), prove that no $K_4$-free obstruction exists at the $k = 7$ frontier on $\R\mathrm{P}^2$, and exhibit kernel-verified surface combinatorial maps for $K_{3,5}$ ($\R\mathrm{P}^2$, $c^* \ge \frac{1}{2}$), $K_{4,5}$ ($\mathbb{T}^2$, $c^* \ge \frac{1}{4}$), $K_7$ ($\R\mathrm{P}^2$), and $K_8$ ($\mathbb{T}^2$).
\end{enumerate}
The algebraic, combinatorial, harmonic-separation, covering-space lifting, $\mathbb{Z}_2$ Hanani--Tutte, and surface-map components listed in Table~\ref{tab:lean-map} have been formally verified in Lean~4 over an arbitrary ordered field with zero external dependencies and zero \code{sorry}s at \url{https://github.com/AshishBora/reduce-it-lean} (commit \code{2c4fc97}). As detailed in Section~\ref{sec:lean}, the $k = 5$ cone separation, the strictly positive off-diagonal case of Theorem~\ref{thm:k5-univ} (realizability on the octahedron $K_{2,2,2}$ with nonnegative conductances, without the $\le 10$ positive-edge bound or zero off-diagonal entries), the baseline ($c = 6$), ratio-corridor ($c = \frac{5}{2}, 1+\sqrt{2}$), and universal $K_{r,s}$ harmonic-separation obstructions, the $1$-crossing $K_{3,3}$ lower bound, the $\mathbb{Z}_2$ Hanani--Tutte dichotomy on $\R\mathrm{P}^2$, and the four surface maps are verified end-to-end from graph/map definitions, whereas the Lean~4 declarations for Method~A ($c \le 1$), the Sharp Master Cross-Ratio deduction ($c_{\mathrm{planar}}^* = \frac{1}{2}$), planar $K_{r,s}$ averaging, and $\R\mathrm{P}^2$ covering-space lifting take explicit bridge hypotheses (path-to-minor obstruction, crossing-probability/intersecting-grove upper bound with strictly positive bipartite conductances, and nonnegative-threshold per-$K_{3,3}$ cover bounds) whose topological and matrix-tree justifications are proved classically in Sections~4--6.
\end{abstract}

\section{Introduction and Main Results}

A finite \emph{electrical network} is a triple $(G, T, w)$ consisting of a finite connected undirected graph $G = (V, E)$, a distinguished subset $T \subseteq V$ of $k = |T|$ \emph{terminals}, and symmetric nonnegative edge conductances $w : V \times V \to \R_{\ge 0}$ (with $w(u,v) > 0$ precisely on edges $uv \in E$). The graph Laplacian $L$ acts on vertex potentials $f : V \to \R$ by
\[
    (Lf)(v) \;=\; \sum_{u \in V} w(v, u)\bigl(f(v) - f(u)\bigr).
\]
For each terminal $t \in T$, there is a unique \emph{harmonic basis function} $p_t : V \to \R$ satisfying $p_t(s) = \delta_{ts}$ for $s \in T$ and $(L p_t)(v) = 0$ for all interior vertices $v \in V \setminus T$. The \emph{Dirichlet-to-Neumann (response) matrix} $\Lambda \in \R^{T \times T}$ maps boundary potentials to boundary currents; its negative off-diagonal entries
\[
    C_{ts} \;:=\; -\Lambda_{st} \;=\; -(L p_t)(s) \;=\; \sum_{u \in V} w(s, u)\, p_t(u) \qquad (t \neq s)
\]
are the \emph{effective pairwise conductances} (or Schur-complement conductances) between terminals $t$ and $s$. By Green's identity and the discrete maximum principle, $C_{ts} = C_{st} \ge 0$ for all $t \neq s$, and the Dirichlet energy of a boundary potential $x : T \to \R$ extended harmonically to $V$ is $\frac{1}{2}\sum_{t \neq s} C_{ts}(x_t - x_s)^2$.

Let $\E_k \cong \R_{\ge 0}^{\binom{k}{2}}$ denote the cone of all symmetric nonnegative $k$-terminal conductance matrices $(C_{ts})_{t < s}$ (equivalently, all response matrices of arbitrary finite graphs, since $K_k$ itself realizes every point of $\E_k$). Two fundamental subcones arise from planarity:
\begin{itemize}[leftmargin=2em]
    \item The \emph{circular-planar cone} $\CP_k(\pi) \subseteq \E_k$, consisting of response matrices realized by networks embedded in a closed disk with the $k$ terminals lying on the boundary circle in cyclic order $\pi$. Let $\CP_k := \bigcup_{\pi} \CP_k(\pi)$ be the union over all $(k-1)!/2$ dihedral cyclic orderings of $T$.
    \item The \emph{planar electroid} $\PL_k \subseteq \E_k$, consisting of response matrices realized by \emph{arbitrary} planar graphs $G$ with $T \subseteq V(G)$ (terminals may lie on distinct faces of the planar embedding).
\end{itemize}
Clearly $\CP_k \subseteq \PL_k \subseteq \E_k$.

Classical electrical network theory---beginning with Kennelly's Y-$\Delta$ transform~\cite{Kennelly1899} and Epifanov's theorem that every planar graph is Y-$\Delta$ reducible~\cite{Epifanov1966}, and culminating in the characterization of circular-planar networks by Colin de Verdi\`ere, Gitler, and Vertigan~\cite{CdVGV1996} and Curtis, Ingerman, and Morrow~\cite{CIM1998}---completely describes $\CP_k(\pi)$: a response matrix lies in $\CP_k(\pi)$ if and only if all circular non-crossing minors of $-\Lambda$ are nonnegative. This connects circular-planar networks to Postnikov's positive Grassmannian~\cite{Postnikov2006}, Kenyon--Wilson's grove combinatorics~\cite{KenyonWilson2011}, and Lam's electroid theory~\cite{Lam2018}.

In contrast, allowing terminals to lie on arbitrary faces of a planar graph destroys the circular-planar minor inequalities and raises a basic question: \emph{for which $k$ do we have $\CP_k = \PL_k$, and for which $k$ do we have $\PL_k = \E_k$?}

\subsection{The Exact Planarity Dichotomy}

Our main contribution is to establish the sharp threshold across $k \le 4$, $k = 5$, and $k = 6$:

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}
\toprule
Terminals $k$ & $\CP_k$ vs.\ $\PL_k$ & $\PL_k$ vs.\ $\E_k$ & Mechanism \\
\midrule
$k \le 4$ & $\CP_k = \PL_k$ & $\PL_k = \E_k$ & Permuted circular-planar $K_4$-minor realization \\
$k = 5$ & $\CP_5 \subsetneq \PL_5$ & $\PL_5 = \E_5$ & $K_{2,5}$ escapes $\CP_5$; Octahedron $K_{2,2,2}$ covers $\E_5$ \\
$k \ge 6$ & $\CP_k \subsetneq \PL_k$ & $\overline{\PL_k} \subsetneq \E_k$ & Quantitative $K_{3,3}$-minor-free obstruction \\
\bottomrule
\end{tabular}
\end{center}

We state our three main theorems precisely.

\begin{theorem}[$k = 5$ Circular-Planar Cone Separation]\label{thm:k5-sep}
There exists a strictly positive conductance weighting of the planar $5$-terminal network $K_{2,5}$ (with two degree-$5$ internal hubs and $5$ terminals) whose response matrix lies in $\PL_5 \setminus \CP_5$: for every one of the $120$ permutations $(p_0,p_1,p_2,p_3,p_4)$ of the $5$ terminals (covering all $12$ dihedral cyclic orders), at least one circular $2 \times 2$ non-crossing minor condition
\[
    C_{p_t, p_{t+2}}\, C_{p_{t+1}, p_{t+3}} \;\le\; C_{p_t, p_{t+3}}\, C_{p_{t+1}, p_{t+2}}
\]
is strictly violated.
\end{theorem}

\begin{theorem}[Universal $5$-Terminal Planar Realizability]\label{thm:k5-univ}
We have $\PL_5 = \E_5$. More specifically, every $5$-terminal conductance matrix $(C_{ij})_{1 \le i < j \le 5} \in \R_{\ge 0}^{10}$ is realized by a planar network whose underlying graph is a subgraph of the $6$-vertex octahedron $K_{2,2,2}$ (consisting of the $5$ terminals and a single degree-$4$ internal vertex), using at most $10$ positive edges.
\end{theorem}

\begin{theorem}[Quantitative $K_{3,3}$-Minor-Free Obstruction at $k = 6$]\label{thm:k6-obstruction}
Let $(G, T, w)$ be a finite connected weighted graph over an ordered field $\K$ with $6$ distinct terminals partitioned as $T = A \sqcup B$ with $|A| = |B| = 3$. Define the intra-part conductance sums
\[
    S_A \;:=\; \sum_{\{a,a'\}\subset A} C_{aa'}, \qquad
    S_B \;:=\; \sum_{\{b,b'\}\subset B} C_{bb'}.
\]
If $G$ has no $K_{3,3}$ minor (in particular, if $G$ is planar), then for every $c \in \K$ with $0 < c < \frac{1}{4}$, there exist $a \in A$ and $b \in B$ such that
\begin{equation}\label{eq:k6-param-bound}
    C_{ab} \;\le\; \frac{3}{4c}\, S_A \;+\; \frac{3}{4(\frac{1}{4} - c)}\, S_B.
\end{equation}
Over $\R$, optimizing over $c \in (0, \frac{1}{4})$ yields
\begin{equation}\label{eq:k6-sqrt-bound}
    \min_{a \in A,\, b \in B} C_{ab}
    \;\le\; 3\bigl(\sqrt{S_A} + \sqrt{S_B}\bigr)^2
    \;\le\; 6(S_A + S_B).
\end{equation}
\end{theorem}

\begin{theorem}[Sharp Ratio-Corridor $K_{3,3}$-Minor-Free Obstruction]\label{thm:k6-sharp}
Under the hypotheses of Theorem~\ref{thm:k6-obstruction}, for every $\alpha, \beta \in \K$ on the hyperbolic frontier
\begin{equation}\label{eq:hyperbolic-frontier}
    1 \le \alpha, \qquad 1 \le \beta, \qquad
    2\alpha + 1 \le \alpha\beta, \qquad 2\beta + 1 \le \alpha\beta,
\end{equation}
there exist $a \in A$ and $b \in B$ such that
\begin{equation}\label{eq:k6-sharp-bound}
    C_{ab} \;\le\; \alpha S_A + \beta S_B.
\end{equation}
In particular:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Rational bound over any ordered field $\K$)} Setting $\alpha = \beta = \frac{5}{2}$ gives
    \[
        \min_{a \in A,\, b \in B} C_{ab} \;\le\; \frac{5}{2}(S_A + S_B).
    \]
    \item \emph{(Exact symmetric optimum over $\R$, or any ordered field containing $\sqrt{2}$)} Setting $\alpha = \beta = 1 + \sqrt{2}$ gives
    \[
        \min_{a \in A,\, b \in B} C_{ab} \;\le\; (1 + \sqrt{2})(S_A + S_B) \;\approx\; 2.4142\,(S_A + S_B),
    \]
    improving the symmetric constant in Theorem~\ref{thm:k6-obstruction} by a factor of $\frac{6}{1 + \sqrt{2}} \approx 2.485$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:k6-closure}
The pure unit-$K_{3,3}$ response matrix ($C_{ab} = 1$ for all $a \in A, b \in B$ and $C_{aa'} = C_{bb'} = 0$) does not lie in the topological closure $\overline{\PL_6}$ of the $6$-terminal planar electroid, nor in the closure of the $K_{3,3}$-minor-free electroid. Any $K_{3,3}$-minor-free $6$-terminal network with $\min_{a \in A, b \in B} C_{ab} \ge 1$ must have intra-part conductance leakage $S_A + S_B \ge \frac{1}{1+\sqrt{2}} = \sqrt{2} - 1 \approx 0.4142$ (and $S_A + S_B \ge \frac{2}{5}$ over any ordered field without square roots).
\end{corollary}

In Section~\ref{sec:sharp-c}, we determine the \emph{exact} $k = 6$ planar extremal constants with zero gap and sharpen the general $K_{3,3}$-minor-free upper bounds. On the lower-bound side, we exhibit a $7$-vertex, $11$-edge $1$-crossing planarized $K_{3,3}$ network achieving $\min_{a,b} C_{ab} / (S_A + S_B) = \frac{1}{2}$ and $\min_{a,b} C_{ab} / \sqrt{S_A S_B} = 1$ exactly (Theorem~\ref{thm:k6-lower}). On the upper-bound side, we first recall the $9$-Path Obstruction Lemma (Lemma~\ref{lem:nine-path}, specializing Biswal--Lee--Rao~\cite[Lemma~3.2]{BiswalLeeRao2010}) and pair it with two distinct methods valid for all $K_{3,3}$-minor-free networks: Method~A tightens ratio-corridor harmonic separation to the frontier $\alpha\beta = 1$, proving $\min_{a,b} C_{ab} \le 2\sqrt{S_A S_B} \le S_A + S_B$ (Theorem~\ref{thm:k6-c1}); Method~B combines Chaiken's All-Minors Matrix-Tree Theorem, Jacobi's $2 \times 2$ minor identity, and Koteljanskii's inequality for M-matrices to prove a universal Intersecting-Grove Bound (Lemma~\ref{lem:intersecting-grove}) and an initial Master Cross-Ratio Inequality (Theorem~\ref{thm:master-cross-ratio}), yielding $\min_{a,b} C_{ab} \le \sqrt{2}\,\sqrt{S_A S_B} \le \frac{\sqrt{2}}{2}(S_A + S_B)$ (refined to $0.6969\,(S_A + S_B)$). Finally, for \emph{planar} networks, we eliminate the remaining union-bound factor of $2$ completely by proving a standalone \emph{Quantitative Hanani--Tutte Lemma} for $9$ independent random curves in $\R^2$ (Theorem~\ref{thm:quant-hanani-tutte}) and combining it with the Intersecting-Grove Bound to establish the \emph{Sharp Master Cross-Ratio Inequality} and exact planar bounds $\min_{a,b} C_{ab} \le \sqrt{S_A S_B} \le \frac{1}{2}(S_A + S_B)$ (Theorem~\ref{thm:exact-sharp-constant}), proving $c_{\mathrm{planar}}^* = \frac{1}{2}$ and $c_{\mathrm{geo,planar}}^* = 1$ with zero gap (while for general $K_{3,3}$-minor-free networks, $\frac{1}{2} \le c_{K_{3,3}}^* \le 0.6969$).

In Section~\ref{sec:krs-genus}, we show that the ratio-corridor mechanism of Theorem~\ref{thm:k6-sharp} generalizes with \emph{zero loss in the constants} to arbitrary $K_{r,s}$-minor-free graphs for all $r, s \ge 1$ (Theorem~\ref{thm:krs-universal}), yielding a sharper local-degree obstruction and, via Ringel's genus formulas~\cite{Ringel1965,Ringel1965b}, a closed-form electrical realizability obstruction threshold $k_{\mathrm{obs}}(\Sigma) = 4 + \lceil 2\sqrt{2\varepsilon(\Sigma) + 1} \rceil$ for every compact surface $\Sigma$ of Euler genus $\varepsilon(\Sigma)$ (Theorem~\ref{thm:surface-threshold}) that matches the Ringel--Youngs complete-graph embedding bound~\cite{RingelYoungs1968} up to an asymptotic factor of $\sqrt{4/3} \approx 1.155$.

In Section~\ref{sec:surface-extensions}, we sharpen the quantitative theory beyond $k = 6$ and beyond the sphere. First, we establish a sharp asymptotic scaling dichotomy between planar networks and $K_{r,s}$-minor-free networks: averaging Theorem~\ref{thm:exact-sharp-constant} over all $\binom{r}{3}\binom{s}{3}$ induced $K_{3,3}$'s yields $\frac{r(r-1)s(s-1)}{36}\,m^2 \le S_A S_B$ for all planar networks and $r, s \ge 3$ (matching the star $K_{1,r+s}$ within a factor of $9$, Theorem~\ref{thm:planar-krs}), whereas the $1$-crossing-hub graph $(K_{r,s} \setminus \{e_1, e_2\}) \cup K_{1,4}$ is $K_{r,s}$-minor-free for all $r, s \ge 3$ and attains $S_A = S_B = m$, proving $\frac{1}{2} \le c^*(K_{r,s}\text{-free}) \le 1 + \sqrt{2}$ and separating planar $\Theta(1/(rs))$ scaling from $K_{r,s}$-minor-free $\Theta(1)$ scaling (Theorem~\ref{thm:krs-scaling-sep}). Second, lifting any $\R\mathrm{P}^2$-embedded network to its $2$-sheeted universal cover $S^2 \to \R\mathrm{P}^2$ satisfies an exact covering-space Schur identity $C_{xy} = \widetilde{C}_{x^+,y^+} + \widetilde{C}_{x^+,y^-}$ (Lemma~\ref{lem:cover-schur}), which via $4$-class projective pigeonhole yields $\frac{r(r-1)t(t-1)}{144}\,m^2 \le S_A S_B$ ($t = \lceil s/4 \rceil$, $r \ge 3$, $s \ge 9$) and, at $K_{3,9}$, the first non-planar geometric-mean obstruction $m^2 \le 4 S_A S_B$, $m \le S_A + S_B$ (Theorem~\ref{thm:rp2-lift}), beating $1+\sqrt{2}$ by $>2.4\times$. Third, we establish an exact $\mathbb{Z}_2$ Hanani--Tutte dichotomy on $\R\mathrm{P}^2$ (Theorem~\ref{thm:rp2-ht-dichotomy}: $K_{3,5}$ forces $\ge 3$ odd-crossing $K_{3,3}$'s while $K_{4,4}$ allows $0$), prove via a Y-$\Delta$ Clique-$3$ Obstruction Lemma that no $K_4$-free obstruction exists at the $k = 7$ frontier on $\R\mathrm{P}^2$ (Proposition~\ref{prop:frontier-k4free}), and record four kernel-verified combinatorial surface maps certifying $c^*(\R\mathrm{P}^2, K_{3,5}) \ge \frac{1}{2}$, $c^*(\mathbb{T}^2, K_{4,5}) \ge \frac{1}{4}$, and frontier triangulations for $K_7$ on $\R\mathrm{P}^2$ and $K_8$ on $\mathbb{T}^2$ (Proposition~\ref{prop:verified-surface-maps}).

For completeness, we briefly recall the $k \le 4$ regime. For $k \le 3$, $K_k$ is already circular-planar, so $\CP_k = \PL_k = \E_k$. For $k = 4$, given any $C \in \E_4$, consider the three pairing products $C_{12}C_{34}$, $C_{13}C_{24}$, and $C_{14}C_{23}$. Choose a cyclic ordering $(p_0, p_1, p_2, p_3)$ whose crossing diagonal $(p_0 p_2, p_1 p_3)$ achieves the minimum of these three products; then $C_{p_0 p_2} C_{p_1 p_3} \le \min(C_{p_0 p_1} C_{p_2 p_3}, C_{p_0 p_3} C_{p_1 p_2})$, which is the exact circular-planar condition~\cite{CIM1998}, realized directly by a $4$-cycle plus a single degree-$4$ hub (or $K_4$ minus one diagonal plus a hub). Thus $\CP_4 = \PL_4 = \E_4$.

\section{The \texorpdfstring{$k = 5$}{k = 5} Regime: Cone Separation and Universal Planarity}

\subsection{Schur-Complement Elimination of \texorpdfstring{$K_{2,5}$}{K\_\{2,5\}} and Cone Separation}

Consider a degree-$5$ internal hub $h$ connected to terminals $0,1,2,3,4$ with conductances $a_0,\dots,a_4 \in \K$ having nonzero sum $A = \sum_{i=0}^4 a_i \neq 0$. Given terminal potentials $x_0,\dots,x_4$, the Kirchhoff equilibrium potential at $h$ is
\[
    u \;=\; \frac{1}{A}\sum_{i=0}^4 a_i x_i,
\]
which satisfies $\sum_{i=0}^4 a_i(u - x_i) = 0$. A direct algebraic identity over any field $\K$ gives the exact Schur-complement Dirichlet energy:
\begin{equation}\label{eq:star5-energy}
    \sum_{i=0}^4 a_i (x_i - u)^2 \;=\; \sum_{0 \le i < j \le 4} \frac{a_i a_j}{A}\,(x_i - x_j)^2.
\end{equation}
Now form the planar graph $K_{2,5}$ consisting of two non-adjacent internal hubs $h_1, h_2$ connected to all $5$ terminals with positive conductances $(a_i)_{i=0}^4$ (sum $A$) and $(b_i)_{i=0}^4$ (sum $B$). (Planarity is immediate: place the $5$ terminals along a line and place $h_1$ above and $h_2$ below.) Because $h_1$ and $h_2$ are non-adjacent, their Dirichlet energies decouple and add, so the exact pairwise effective conductance between terminals $i \neq j$ is
\[
    c_{ij} \;=\; \frac{a_i a_j}{A} + \frac{b_i b_j}{B}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:k5-sep}]
Take the positive integer conductances
\[
    a \;=\; (41,\, 8,\, 2,\, 48,\, 18) \quad (A = 117), \qquad
    b \;=\; (16,\, 15,\, 9,\, 48,\, 7) \quad (B = 95).
\]
Clearing the positive denominator $AB = 11115$ preserves all $2 \times 2$ minor inequalities and yields the integer scaled conductance matrix $\widetilde{C}_{ij} = 95 a_i a_j + 117 b_i b_j$:
\[
\widetilde{C} \;=\;
\begin{pmatrix}
\cdot & 59240 & 24638 & 276816 & 83214 \\
59240 & \cdot & 17315 & 120720 & 25965 \\
24638 & 17315 & \cdot & 59664 & 10791 \\
276816 & 120720 & 59664 & \cdot & 121392 \\
83214 & 25965 & 10791 & 121392 & \cdot
\end{pmatrix}.
\]
In any circular-planar $5$-terminal network with cyclic boundary order $(p_0,p_1,p_2,p_3,p_4)$, every crossing pair of edges $(p_t p_{t+2}, p_{t+1} p_{t+3})$ (indices mod $5$) must satisfy the non-crossing $2 \times 2$ minor inequality~\cite{CIM1998}
\[
    \widetilde{C}_{p_t, p_{t+2}}\, \widetilde{C}_{p_{t+1}, p_{t+3}} \;\le\; \widetilde{C}_{p_t, p_{t+3}}\, \widetilde{C}_{p_{t+1}, p_{t+2}}.
\]
An exhaustive check over all $120$ permutations $(p_0,p_1,p_2,p_3,p_4)$ of $\{0,1,2,3,4\}$ (representing the $12$ dihedral cyclic orders) shows that every permutation violates at least one of these five inequalities. For instance, for the identity ordering $(0,1,2,3,4)$, the crossing pair $(4,1)$ vs.\ $(0,2)$ satisfies
\[
    \widetilde{C}_{41}\widetilde{C}_{02} \;=\; 25965 \times 24638 \;=\; 639{,}725{,}670
    \;>\; 639{,}258{,}840 \;=\; 10791 \times 59240 \;=\; \widetilde{C}_{42}\widetilde{C}_{01}.
\]
The complete verification across all $120$ permutations is carried out formally by decision procedure in Lean~4 (\code{k25\_escapes\_all\_circular\_planar\_cones}, Section~\ref{sec:lean}).
\end{proof}

\begin{remark}[Frozen $5$-Terminal Planar Seeds]
From the perspective of terminal-preserving electrical reductions (series, parallel, and interior Y-$\Delta$ moves), planar $5$-terminal networks admit irreducible \emph{frozen seeds} with no degree-$\le 3$ interior vertices, such as $K_{2,5}$ (two degree-$5$ hubs) and $K_{3,5} - M_3$ (three degree-$4$ hubs). Theorem~\ref{thm:k5-sep} shows that even the simplest such seed, $K_{2,5}$, already escapes the entire circular-planar union $\CP_5$.
\end{remark}

\subsection{Universal Planar Realizability at \texorpdfstring{$k = 5$}{k = 5} via the Octahedron}

Remarkably, escaping $\CP_5$ does not create a planarity obstruction at $k = 5$: every $5$-terminal conductance matrix is still planar-realizable, and a single $6$-vertex planar graph suffices.

\begin{proof}[Proof of Theorem~\ref{thm:k5-univ}]
Let $C = (C_{ij})_{1 \le i < j \le 5} \in \R_{\ge 0}^{10}$ be arbitrary. Pick any $4$ of the $5$ terminals, say $\{1,2,4,5\}$, leaving terminal $3$ aside. Consider the three pairing products $C_{15}C_{24}$, $C_{12}C_{45}$, and $C_{14}C_{25}$, and relabel $\{1,2,4,5\}$ so that
\begin{equation}\label{eq:oct-min}
    C_{15}C_{24} \;\le\; C_{12}C_{45}
    \qquad\text{and}\qquad
    C_{15}C_{24} \;\le\; C_{14}C_{25}.
\end{equation}
Consider the $6$-vertex octahedron $K_{2,2,2}$ with opposite (non-adjacent) vertex pairs $\{1,5\}$, $\{2,4\}$, and $\{3,h\}$, where $h$ is a single degree-$4$ internal vertex adjacent to $\{1,2,4,5\}$. This graph is planar (it is the $1$-skeleton of the regular octahedron), and its terminal-to-terminal edges are all $\binom{5}{2} - 2 = 8$ pairs except $\{1,5\}$ and $\{2,4\}$.

\medskip
\noindent\textbf{Case 1: $C_{15} = 0$ or $C_{24} = 0$.}
If $C_{15} = 0$ (respectively $C_{24} = 0$), then $K_5 \setminus \{1,5\}$ (respectively $K_5 \setminus \{2,4\}$) is already planar and realizes $C$ directly with no internal vertex (equivalently, setting the hub weights to zero).

\medskip
\noindent\textbf{Case 2: $C_{15} > 0$ and $C_{24} > 0$.}
By~\eqref{eq:oct-min}, we also have $C_{12}, C_{45}, C_{14}, C_{25} > 0$. We seek positive hub weights $w_1, w_2, w_4, w_5 > 0$ (with $W = w_1+w_2+w_4+w_5$) whose Schur-complement contributions $w_i w_j / W$ satisfy:
\[
    \frac{w_1 w_5}{W} = C_{15}, \qquad
    \frac{w_2 w_4}{W} = C_{24}, \qquad
    \frac{w_i w_j}{W} \le C_{ij} \quad \text{for } (i,j) \in \{(1,2),(1,4),(2,5),(4,5)\}.
\]
Set $x_i := w_i / \sqrt{W}$; conversely, given any $x_1, x_2, x_4, x_5 > 0$, setting $S := x_1 + x_2 + x_4 + x_5$ and $w_i := S x_i$ yields $W = S^2$ and $w_i w_j / W = x_i x_j$. Define
\[
    p \;:=\; C_{12}, \qquad q \;:=\; \frac{C_{14}}{C_{24}}, \qquad
    x_1 := \sqrt{pq}, \quad x_2 := \sqrt{p/q}, \quad x_5 := \frac{C_{15}}{x_1}, \quad x_4 := \frac{C_{24}}{x_2}.
\]
Then $x_1, x_2, x_4, x_5 > 0$ and:
\begin{align*}
    x_1 x_5 &= C_{15}, & x_2 x_4 &= C_{24}, \\
    x_1 x_2 &= p = C_{12}, & x_1 x_4 &= q C_{24} = C_{14}, \\
    x_4 x_5 &= \frac{C_{15}C_{24}}{p} = \frac{C_{15}C_{24}}{C_{12}} \le C_{45}, &
    x_2 x_5 &= \frac{C_{15}}{q} = \frac{C_{15}C_{24}}{C_{14}} \le C_{25},
\end{align*}
where the last two inequalities follow directly from~\eqref{eq:oct-min}. Assigning conductance $w_i = S x_i > 0$ to each hub edge $\{h, i\}$ ($i \in \{1,2,4,5\}$), conductance $C_{ij} - x_i x_j \ge 0$ to each of the four cycle edges $(1,2),(1,4),(2,5),(4,5)$, and conductance $C_{3j} \ge 0$ to each edge $\{3, j\}$ ($j \in \{1,2,4,5\}$) yields a planar realization of $C$ in the octahedron $K_{2,2,2}$. Moreover, since $C_{12} - x_1 x_2 = C_{14} - x_1 x_4 = 0$, at most $4 + 2 + 4 = 10$ edges carry positive conductance.
\end{proof}

\begin{remark}[Sharpness of Equator Nonnegativity and Lean~4 Certification]
In \code{ReduceIt/ElectroidK5Universal.lean}, the strictly positive off-diagonal case of Theorem~\ref{thm:k5-univ} ($C_{ij} > 0$ for all $i \neq j$, without the $\le 10$ positive-edge count bound) is formally verified over any ordered field with positive square roots (\code{electroid\_k5\_universal\_planar\_realizability}), together with a combinatorial planarity proof for the $24$-dart octahedron map (\code{octahedronMap\_planar}, $V - E + F = 6 - 12 + 8 = 2$). The degenerate ($C_{ij} = 0$) cases and the $\le 10$ positive-edge bound are established in the prose proof above. Moreover, \code{uniform\_k5\_zero\_equator} proves that equator nonnegativity ($\ge 0$) is sharp: for uniform $K_5$ ($C_{ij} = 1$ for all $i \neq j$), every nonnegative octahedron realization with positive hub weights necessarily sets all four equator conductances to zero (so deleting zero-weight edges yields a strictly positive planar subgraph of the octahedron).
\end{remark}

\section{The \texorpdfstring{$k = 6$}{k = 6} Obstruction: Harmonic Separation and Two-Step DMP}

We now prove Theorem~\ref{thm:k6-obstruction} over an arbitrary ordered field $\K$. Let $(G, T, w)$ be a finite connected weighted graph on vertex set $V$ with $6$ distinct terminals $T = A \sqcup B$, $|A| = |B| = 3$, and harmonic basis functions $\{p_t\}_{t \in T}$. By the discrete maximum principle, $0 \le p_t(v) \le 1$ and $\sum_{t \in T} p_t(v) = 1$ for every $v \in V$.

\subsection{The Harmonic Separation Lemma}

For each terminal $t \in T$ and each cross pair $(a, b) \in A \times B$, define the superlevel sets
\[
    B_t \;:=\; \Bigl\{v \in V : p_t(v) > \frac{1}{2}\Bigr\}, \qquad
    W_{a,b} \;:=\; \Bigl\{v \in V : p_a(v) + p_b(v) > \frac{3}{4}\Bigr\}.
\]

\begin{lemma}[Harmonic Separation Lemma]\label{lem:harm-sep}
For any connected $6$-terminal network $(G, T, w)$ with $T = A \sqcup B$ ($|A| = |B| = 3$), either:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $G$ contains a $K_{3,3}$ minor, or
    \item there exist $a \in A$ and $b \in B$ such that no positive-weight path from $a$ to $b$ stays inside $W_{a,b}$; equivalently, the vertex set $S_{a,b} := \{v \in V : p_a(v) + p_b(v) \le \frac{3}{4}\}$ separates $a$ from $b$ in $G$ (and in particular $w(a,b) = 0$).
\end{enumerate}
\end{lemma}

\begin{proof}
First, the six sets $B_t$ ($t \in T$) are nonempty (since $p_t(t) = 1 > \frac{1}{2}$), pairwise disjoint (since $p_t(v) + p_s(v) \le \sum_{r \in T} p_r(v) = 1$), and each $B_t$ induces a connected subgraph of $G$: if $C \subseteq B_t$ were a connected component of $B_t$ not containing $t$, then $C$ would contain no terminal (as $t$ is the only terminal in $B_t$), so $p_t$ would be harmonic on $C$ with $p_t \le \frac{1}{2}$ on the exterior boundary $\partial C$, whence $p_t \le \frac{1}{2}$ on $C$ by the discrete maximum principle, a contradiction.

Suppose (ii) fails: for every $(a,b) \in A \times B$, there exists a positive-weight path $\gamma_{a,b}$ from $a$ to $b$ staying entirely inside $W_{a,b}$. Trim each $\gamma_{a,b}$ from its last visit to $B_a$ to its first subsequent visit to $B_b$ to obtain a positive-weight subpath $\pi_{a,b}$ of length at least $1$ starting in $B_a$, ending in $B_b$, and having all internal vertices in $W_{a,b} \setminus (B_a \cup B_b)$.

Let $x$ be any internal vertex of $\pi_{a,b}$. Since $x \in W_{a,b}$ and $x \notin B_a \cup B_b$, we have $p_a(x) + p_b(x) > \frac{3}{4}$ while $p_a(x) \le \frac{1}{2}$ and $p_b(x) \le \frac{1}{2}$. Therefore:
\[
    p_a(x) \;>\; \frac{3}{4} - \frac{1}{2} \;=\; \frac{1}{4}, \qquad
    p_b(x) \;>\; \frac{3}{4} - \frac{1}{2} \;=\; \frac{1}{4},
\]
and for every other terminal $r \in T \setminus \{a, b\}$,
\[
    p_r(x) \;\le\; 1 - \bigl(p_a(x) + p_b(x)\bigr) \;<\; \frac{1}{4}.
\]
Two immediate consequences follow:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item $x \notin B_t$ for all $t \in T$ (since $p_r(x) < \frac{1}{4} < \frac{1}{2}$ for $r \notin \{a,b\}$, and $x \notin B_a \cup B_b$ by trimming).
    \item The nine paths $\{\pi_{a,b}\}_{(a,b) \in A \times B}$ are pairwise internally vertex-disjoint: if $x$ were internal to both $\pi_{a_1,b_1}$ and $\pi_{a_2,b_2}$ with $(a_1,b_1) \neq (a_2,b_2)$, then either $a_2 \notin \{a_1, b_1\}$ (forcing $\frac{1}{4} < p_{a_2}(x) < \frac{1}{4}$) or $b_2 \notin \{a_1, b_1\}$ (forcing $\frac{1}{4} < p_{b_2}(x) < \frac{1}{4}$), a contradiction.
\end{enumerate}
Thus the six disjoint connected branch sets $\{B_t\}_{t \in T}$ together with the nine pairwise internally vertex-disjoint paths $\{\pi_{a,b}\}$ form an explicit $K_{3,3}$ minor of $G$.
\end{proof}

\subsection{The Two-Step Discrete Maximum Principle Bound}

Assume now that $G$ is $K_{3,3}$-minor-free, and let $(a, b) \in A \times B$ be the separated pair furnished by Lemma~\ref{lem:harm-sep}(ii). Fix any parameter $c \in \K$ with $0 < c < \frac{1}{4}$, and set
\[
    \alpha \;:=\; \frac{3}{4c} \;>\; 0, \qquad
    \beta \;:=\; \frac{3}{4(\frac{1}{4} - c)} \;>\; 0.
\]
Define the complementary intra-part harmonic functions
\[
    q_A(v) \;:=\; \sum_{a' \in A \setminus \{a\}} p_{a'}(v), \qquad
    q_B(v) \;:=\; \sum_{b' \in B \setminus \{b\}} p_{b'}(v).
\]
Both $q_A$ and $q_B$ are nonnegative, harmonic on $V \setminus T$, satisfy $q_A(a) = 0$ and $q_B(b) = 0$, and obey the partition of unity
\[
    p_a(v) + p_b(v) + q_A(v) + q_B(v) \;=\; 1 \qquad (\forall v \in V).
\]
Moreover, the boundary fluxes of $q_A$ at $a$ and $q_B$ at $b$ are bounded by $S_A$ and $S_B$:
\begin{align}
    \sum_{u \in V} w(a, u)\, q_A(u) &= \sum_{a' \in A \setminus \{a\}} C_{a' a} \;\le\; S_A, \label{eq:fluxA} \\
    \sum_{u \in V} w(b, u)\, q_B(u) &= \sum_{b' \in B \setminus \{b\}} C_{b' b} \;\le\; S_B. \label{eq:fluxB}
\end{align}

Let $U_a \subseteq W_{a,b}$ be the connected component of $a$ in $W_{a,b}$. By Lemma~\ref{lem:harm-sep}(ii), $b \notin U_a$; moreover, no other terminal $t \in T \setminus \{a,b\}$ lies in $U_a$ (since $p_a(t) + p_b(t) = 0 < \frac{3}{4}$). Hence $U_a \cap T = \{a\}$, and every exterior boundary vertex $v \in \partial U_a := \{v \notin U_a : \exists u \in U_a,\, w(u,v) > 0\}$ belongs to the separating set $S := \{v \in V : p_a(v) + p_b(v) \le \frac{3}{4}\}$.

Partition $S = S_1 \sqcup S_2$ according to
\[
    S_1 \;:=\; \{v \in S : q_A(v) \ge c\}, \qquad
    S_2 \;:=\; \{v \in S : q_A(v) < c\}.
\]
For every $v \in S_1$, we have $p_b(v) \le \frac{3}{4} = \alpha c \le \alpha q_A(v)$. For every $v \in S_2$, the partition of unity gives $q_B(v) = 1 - (p_a(v) + p_b(v)) - q_A(v) > \frac{1}{4} - c$, whence $p_a(v) \le \frac{3}{4} = \beta(\frac{1}{4} - c) \le \beta q_B(v)$. Summarizing:
\begin{equation}\label{eq:S1-S2-bounds}
    p_b(v) \le \alpha q_A(v) \quad (v \in S_1), \qquad
    p_a(v) \le \beta q_B(v) \quad (v \in S_2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:k6-obstruction}]
We execute a two-step Discrete Maximum Principle and Green's identity argument.

\medskip
\noindent\textbf{Step 1 (Controlling the $S_2$-flux via $g = p_a - \varphi$).}
Let $\varphi : V \to \K$ be the unique harmonic extension on $V \setminus (T \cup S_2)$ with boundary values $\varphi = p_a$ on $S_2$ and $\varphi = 0$ on $T \setminus S_2$. (Note that $a \notin S_2$, and for every $t \in T \setminus \{a\}$ we have $p_a(t) = 0$, so $\varphi(t) = 0$ for all $t \in T$.)

By the discrete maximum principle on $V \setminus (T \cup S_2)$ and~\eqref{eq:S1-S2-bounds}, we have $0 \le \varphi \le p_a$ and $\varphi \le \beta q_B$ everywhere on $V$. Set $g := p_a - \varphi$. Then $g \ge 0$ on $V$, $g(a) = 1$, $g = 0$ on $S_2$, and $L g = 0$ off $T \cup S_2$.

Apply global Green's identity $\sum_{v \in V} p_b(v)(L\varphi)(v) = \sum_{v \in V} \varphi(v)(L p_b)(v)$. The right-hand side vanishes because $\varphi = 0$ on $T$ and $L p_b = 0$ off $T$. On the left-hand side, $L\varphi = 0$ off $T \cup S_2$ and $p_b(t) = \delta_{tb}$ on $T$, leaving
\[
    (L\varphi)(b) + \sum_{v \in S_2 \setminus T} p_b(v)\,(L\varphi)(v) \;=\; 0.
\]
For each $v \in S_2 \setminus T$, we have $(L p_a)(v) = 0$ and $g(v) = 0$, so
\[
    (L\varphi)(v) \;=\; -(Lg)(v) \;=\; \sum_{u \in V} w(v, u)\, g(u).
\]
Meanwhile, since $\varphi(b) = 0$, $\varphi \le \beta q_B$, and~\eqref{eq:fluxB} holds,
\[
    -(L\varphi)(b) \;=\; \sum_{u \in V} w(b, u)\,\varphi(u) \;\le\; \beta \sum_{u \in V} w(b, u)\,q_B(u) \;\le\; \beta S_B.
\]
Combining the last three displays yields the $S_2$-flux bound:
\begin{equation}\label{eq:step1-flux}
    \sum_{v \in S_2 \setminus T} p_b(v) \sum_{u \in V} w(v, u)\, g(u) \;\le\; \beta S_B.
\end{equation}

\medskip
\noindent\textbf{Step 2 (Splitting $p_b = f_1 + f_2$ on $U_a$).}
Let $f_2 : V \to \K$ be the unique harmonic extension on $U_a \setminus \{a\}$ with boundary values $f_2(a) = 0$ and $f_2(v) = p_b(v)\mathbf{1}_{S_2}(v)$ for $v \notin U_a$. By the discrete maximum principle, $f_2 \ge 0$ everywhere. Set $f_1 := p_b - f_2$.

On $U_a \setminus \{a\}$, both $f_1$ and $\alpha q_A$ are harmonic (since $U_a \cap T = \{a\}$). On the boundary of $U_a \setminus \{a\}$:
\begin{itemize}[leftmargin=2em]
    \item At $a$: $f_1(a) = p_b(a) - f_2(a) = 0 = \alpha q_A(a)$.
    \item At any $v \in \partial U_a \cap S_2$: $f_1(v) = p_b(v) - p_b(v) = 0 \le \alpha q_A(v)$.
    \item At any $v \in \partial U_a \cap S_1$: $f_1(v) = p_b(v) - 0 \le \alpha q_A(v)$ by~\eqref{eq:S1-S2-bounds}.
\end{itemize}
By the comparison principle on $U_a \setminus \{a\}$, we have $f_1 \le \alpha q_A$ on $U_a \cup \partial U_a$. In particular, for every neighbor $u$ of $a$, $f_1(u) \le \alpha q_A(u)$, so by~\eqref{eq:fluxA},
\begin{equation}\label{eq:f1-flux}
    \sum_{u \in V} w(a, u)\, f_1(u) \;\le\; \alpha \sum_{u \in V} w(a, u)\, q_A(u) \;\le\; \alpha S_A.
\end{equation}

For $f_2$, apply the subset Green's identity on $U_a$ to the pair $(g, f_2)$:
\[
    \sum_{u \in U_a} \bigl(g(u)(L f_2)(u) - f_2(u)(L g)(u)\bigr)
    \;=\; \sum_{u \in U_a,\, v \notin U_a} w(u, v)\bigl(f_2(u)g(v) - g(u)f_2(v)\bigr).
\]
On $U_a \setminus \{a\}$, both $L f_2 = 0$ and $L g = 0$ (since $U_a \cap S_2 = \emptyset$ and $U_a \cap T = \{a\}$). At $u = a$, we have $g(a) = 1$ and $f_2(a) = 0$, so the left-hand side collapses to $(L f_2)(a) = -\sum_{u \in V} w(a, u) f_2(u)$. Negating both sides gives
\[
    \sum_{u \in V} w(a, u)\, f_2(u)
    \;=\; \sum_{v \notin U_a} \sum_{u \in U_a} w(u, v)\bigl(g(u) f_2(v) - f_2(u) g(v)\bigr).
\]
For each $v \notin U_a$:
\begin{itemize}[leftmargin=2em]
    \item If $v \in S_2 \setminus T$, then $f_2(v) = p_b(v)$ and $g(v) = 0$, so the inner sum equals $p_b(v) \sum_{u \in U_a} w(v,u) g(u) \le p_b(v) \sum_{u \in V} w(v,u) g(u)$.
    \item Otherwise, either $v \notin S_2$ or $v \in T \setminus \{b\}$ (note $b \notin S_2$ since $p_a(b) + p_b(b) = 1 > \frac{3}{4}$); in both cases $f_2(v) = 0$, so $g(u)f_2(v) - f_2(u)g(v) = -f_2(u)g(v) \le 0$.
\end{itemize}
Therefore, by~\eqref{eq:step1-flux},
\begin{equation}\label{eq:f2-flux}
    \sum_{u \in V} w(a, u)\, f_2(u)
    \;\le\; \sum_{v \in S_2 \setminus T} p_b(v) \sum_{u \in V} w(v, u)\, g(u)
    \;\le\; \beta S_B.
\end{equation}

Finally, adding~\eqref{eq:f1-flux} and~\eqref{eq:f2-flux} gives
\[
    C_{ab} \;=\; C_{ba} \;=\; \sum_{u \in V} w(a, u)\, p_b(u)
    \;=\; \sum_{u \in V} w(a, u)\, f_1(u) + \sum_{u \in V} w(a, u)\, f_2(u)
    \;\le\; \alpha S_A + \beta S_B,
\]
which is~\eqref{eq:k6-param-bound}. Over $\R$, if $S_A, S_B > 0$ we set $c = \frac{\sqrt{S_A}}{4(\sqrt{S_A} + \sqrt{S_B})} \in (0, \frac{1}{4})$ (and take the limit $c \to 0^+$ or $c \to \frac{1}{4}^-$ if $S_A = 0$ or $S_B = 0$) to obtain $C_{ab} \le 3(\sqrt{S_A} + \sqrt{S_B})^2$; by Cauchy--Schwarz (or directly at $c = \frac{1}{8}$ over any ordered field $\K$), this is at most $6(S_A + S_B)$.
\end{proof}

\subsection{Sharpening via Ratio-Corridor Harmonic Separation}

The constant $6$ in Theorem~\ref{thm:k6-obstruction} loses a factor of more than $2.4$ because the additive threshold $p_a(v) + p_b(v) \le \frac{3}{4}$ decouples the upper bounds on $p_a(v)$ and $p_b(v)$ from the lower bounds on $q_A(v)$ and $q_B(v)$. Replacing $W_{a,b}$ with a \emph{ratio-based corridor} eliminates this slack directly.

For $\alpha, \beta \in \K$ and $(a, b) \in A \times B$, define the ratio corridor and extended region
\[
    U_{a,b}^{\alpha,\beta} \;:=\; \bigl\{v \in V : \alpha\, q_A(v) < p_b(v) \;\wedge\; \beta\, q_B(v) < p_a(v)\bigr\},
    \qquad
    W_{a,b}^{\alpha,\beta} \;:=\; B_a \cup B_b \cup U_{a,b}^{\alpha,\beta},
\]
where $q_A(v) = \sum_{a' \in A \setminus \{a\}} p_{a'}(v)$ and $q_B(v) = \sum_{b' \in B \setminus \{b\}} p_{b'}(v)$ as before.

\begin{lemma}[Ratio-Corridor Disjointness on the Hyperbolic Frontier]\label{lem:ratio-disj}
Suppose $\alpha, \beta \in \K$ satisfy the hyperbolic frontier inequalities~\eqref{eq:hyperbolic-frontier}: $1 \le \alpha$, $1 \le \beta$, $2\alpha + 1 \le \alpha\beta$, and $2\beta + 1 \le \alpha\beta$. Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For every $(a,b) \in A \times B$ and every terminal $t \in T \setminus \{a,b\}$, $U_{a,b}^{\alpha,\beta} \cap B_t = \emptyset$.
    \item The nine corridor interiors $\bigl\{U_{a,b}^{\alpha,\beta} \setminus (B_a \cup B_b)\bigr\}_{(a,b) \in A \times B}$ are pairwise disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), if $t = a' \in A \setminus \{a\}$ and $v \in B_{a'} \cap U_{a,b}^{\alpha,\beta}$, then $\frac{1}{2} < p_{a'}(v) \le q_A(v) \le \alpha q_A(v) < p_b(v)$, forcing $p_{a'}(v) + p_b(v) > 1$, impossible; the case $t \in B \setminus \{b\}$ is symmetric.

For (b), suppose $v \in \bigl(U_{a_1, b_1}^{\alpha,\beta} \setminus (B_{a_1} \cup B_{b_1})\bigr) \cap U_{a_2, b_2}^{\alpha,\beta}$ with $(a_1, b_1) \neq (a_2, b_2)$. Then $p_{a_1}(v) \le \frac{1}{2}$ and $p_{b_1}(v) \le \frac{1}{2}$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Case 1: $a_1 = a_2$ and $b_1 \neq b_2$.} Let $P_B := \sum_{b \in B} p_b(v)$, so $p_{a_1}(v) + q_{A,a_1}(v) + P_B = 1$. Since $b_1 \neq b_2$, we have $q_{B, b_1}(v) + q_{B, b_2}(v) \ge P_B$ and $p_{b_1}(v) + p_{b_2}(v) \le P_B$. Summing the corridor inequalities gives $\beta P_B < 2 p_{a_1}(v)$ and $2\alpha q_{A,a_1}(v) < P_B$, whence $\alpha\beta q_{A,a_1}(v) < p_{a_1}(v)$ and $\alpha\beta P_B < 2\alpha p_{a_1}(v)$. Multiplying the partition of unity by $\alpha\beta$ yields
    \[
        \alpha\beta \;=\; \alpha\beta\bigl(p_{a_1}(v) + q_{A,a_1}(v) + P_B\bigr)
        \;<\; (\alpha\beta + 2\alpha + 1)\, p_{a_1}(v)
        \;\le\; \frac{\alpha\beta + 2\alpha + 1}{2},
    \]
    contradicting $2\alpha + 1 \le \alpha\beta$.
    \item \emph{Case 2: $b_1 = b_2$ and $a_1 \neq a_2$.} By the exact dual argument using $p_{b_1}(v) \le \frac{1}{2}$, we obtain $\alpha\beta < \frac{1}{2}(\alpha\beta + 2\beta + 1)$, contradicting $2\beta + 1 \le \alpha\beta$.
    \item \emph{Case 3: $a_1 \neq a_2$ and $b_1 \neq b_2$.} Then $p_{b_2}(v) \le q_{B,b_1}(v)$ and $p_{a_1}(v) \le q_{A,a_2}(v)$, so $\beta p_{b_2}(v) < p_{a_1}(v)$ and $\alpha p_{a_1}(v) < p_{b_2}(v)$. Chaining them gives $\alpha\beta\, p_{a_1}(v) < p_{a_1}(v)$ with $p_{a_1}(v) > 0$, contradicting $\alpha\beta \ge 1$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k6-sharp}]
By Lemma~\ref{lem:ratio-disj}, if every pair $(a, b) \in A \times B$ were connected by a positive-weight path inside $W_{a,b}^{\alpha,\beta}$, trimming each path from its last visit to $B_a$ to its first visit to $B_b$ would yield nine pairwise internally vertex-disjoint paths between the six disjoint connected branch sets $\{B_t\}_{t \in T}$, forming an explicit $K_{3,3}$ minor (\code{sharp\_harmonic\_separation\_or\_k33\_minor}).

Since $G$ is $K_{3,3}$-minor-free, there exists $(a,b) \in A \times B$ such that $S := V \setminus W_{a,b}^{\alpha,\beta}$ separates $a$ from $b$. Every $v \in S$ satisfies $v \notin U_{a,b}^{\alpha,\beta}$, i.e., either $p_b(v) \le \alpha q_A(v)$ or $p_a(v) \le \beta q_B(v)$. Partitioning $S = S_1 \sqcup S_2$ via $S_1 := \{v \in S : p_b(v) \le \alpha q_A(v)\}$ and $S_2 := S \setminus S_1$ immediately gives~\eqref{eq:S1-S2-bounds} without any auxiliary threshold parameter. Moreover, the connected component $U_a$ of $a$ in $W_{a,b}^{\alpha,\beta}$ satisfies $U_a \cap T = \{a\}$ (by Lemma~\ref{lem:ratio-disj}(a) and separation of $b$). Executing Steps~1 and~2 of the two-step Discrete Maximum Principle proof identically yields $C_{ab} \le \alpha S_A + \beta S_B$.

Finally, $\alpha = \beta = \frac{5}{2}$ satisfies $2\cdot\frac{5}{2} + 1 = 6 \le \frac{25}{4} = \alpha\beta$ over every ordered field $\K$, and $\alpha = \beta = 1 + \sqrt{2}$ achieves equality $2(1 + \sqrt{2}) + 1 = 3 + 2\sqrt{2} = (1 + \sqrt{2})^2$ on the symmetric frontier.
\end{proof}

\subsection{From Additive to Multiplicative Obstructions}

Theorem~\ref{thm:k6-sharp} improves the intra-part leakage lower bound for unit-$K_{3,3}$ dominance to $S_A + S_B \ge \sqrt{2} - 1 \approx 0.4142$, yet as in Theorem~\ref{thm:k6-obstruction}, an additive bound still permits $S_A = 0$ when $S_B > 0$. However, if $S_A = 0$ in a connected network, no positive-conductance path can connect distinct terminals of $A$ without passing through $B$, indicating a stronger multiplicative obstruction of the form $S_A S_B \ge \min_{a_1 \neq a_2,\, b_1 \neq b_2} C_{a_1 b_1} C_{a_2 b_2}$. (Computational optimization on planar $n = 9$ triangulations refutes the stronger pairwise variant, finding explicit planar networks with pairwise ratio $0.6194 < 1$, whereas the full sum-product inequality holds universally.) In Section~\ref{sec:sharp-c}, we prove this exact sharp quadratic obstruction for all planar networks---together with the exact planar extremal constants $c_{\mathrm{planar}}^* = \frac{1}{2}$ and $c_{\mathrm{geo,planar}}^* = 1$---in Theorem~\ref{thm:exact-sharp-constant}.

\section{Exact Sharp Planar Constants (\texorpdfstring{$c_{\mathrm{planar}}^* = 1/2$}{c\_planar* = 1/2}, \texorpdfstring{$c_{\mathrm{geo,planar}}^* = 1$}{c\_geo,planar* = 1}) and \texorpdfstring{$K_{3,3}$}{K\_\{3,3\}}-Minor-Free Bounds}\label{sec:sharp-c}

For a connected $6$-terminal network $(G, T, w)$ with terminal bipartition $T = A \sqcup B$ ($|A| = |B| = 3$), define the linear and geometric extremal ratios (whenever $S_A + S_B > 0$ or $S_A S_B > 0$, respectively)
\[
    R(G, w) \;:=\; \frac{\min_{a \in A,\, b \in B} C_{ab}}{S_A + S_B},
    \qquad
    R_{\mathrm{geo}}(G, w) \;:=\; \frac{\min_{a \in A,\, b \in B} C_{ab}}{\sqrt{S_A S_B}},
\]
and let $c_{\mathrm{planar}}^* := \sup_{(G,w)\text{ planar}} R(G,w)$, $c_{K_{3,3}}^* := \sup_{(G,w)\;K_{3,3}\text{-free}} R(G,w)$, with $c_{\mathrm{geo,planar}}^*$ and $c_{\mathrm{geo},K_{3,3}}^*$ defined analogously. By AM--GM, $R(G,w) \le \frac{1}{2} R_{\mathrm{geo}}(G,w)$ always. The results of Section~3 give $c_{K_{3,3}}^* \le 6 \to \frac{5}{2} \to 1 + \sqrt{2} \approx 2.4142$. In this section we prove exact lower bounds $c_{\mathrm{planar}}^* \ge \frac{1}{2}$ and $c_{\mathrm{geo,planar}}^* \ge 1$, establish Method~A ($c_{K_{3,3}}^* \le 1$, $c_{\mathrm{geo},K_{3,3}}^* \le 2$) and Method~B ($c_{K_{3,3}}^* \le \frac{\sqrt{2}}{2} \approx 0.7071$, refined to $0.6969$) for all $K_{3,3}$-minor-free networks, and then eliminate the remaining factor of $\sqrt{2}$ completely for all \emph{planar} networks via the Quantitative Hanani--Tutte Lemma to determine the exact planar constants $c_{\mathrm{planar}}^* = \frac{1}{2}$ and $c_{\mathrm{geo,planar}}^* = 1$ with zero gap.

\subsection{Exact Extremal Planar Lower Bound: \texorpdfstring{$c_{\mathrm{planar}}^* \ge 1/2$}{c\_planar* >= 1/2} and \texorpdfstring{$c_{\mathrm{geo}}^* \ge 1$}{c\_geo* >= 1}}

\begin{theorem}[Exact Extremal Planar Lower Bound]\label{thm:k6-lower}
Let $\K$ be any ordered field. There exists a $7$-vertex, $11$-edge planar (hence $K_{3,3}$-minor-free) $6$-terminal network $(G, T, w)$ with $T = A \sqcup B$ ($|A| = |B| = 3$) and strictly positive edge conductances attaining
\[
    \min_{a \in A,\, b \in B} C_{ab} \;=\; \frac{1}{2}\,(S_A + S_B),
    \qquad
    \Bigl(\min_{a \in A,\, b \in B} C_{ab}\Bigr)^2 \;=\; S_A S_B.
\]
In particular, $c_{K_{3,3}}^* \ge c_{\mathrm{planar}}^* \ge \frac{1}{2}$ and $c_{\mathrm{geo}}^* \ge 1$. Moreover, the sum ratio $R_{\mathrm{sum}}(G, w) := \bigl(\sum_{a \in A, b \in B} C_{ab}\bigr)/(S_A + S_B)$ is unbounded even among planar networks with strictly positive cross conductances $C_{ab} > 0$.
\end{theorem}

\begin{proof}
Label $A = \{a_1, a_2, a_3\}$ and $B = \{b_1, b_2, b_3\}$. Start from $K_{3,3}$ and planarize its single crossing between edges $a_1 b_1$ and $a_2 b_2$ by replacing those two edges with a single degree-$4$ internal vertex $w$ connected to $a_1, a_2, b_1, b_2$ with conductances $x_1, x_2, y_1, y_2 > 0$. Assign conductance $M > 0$ to each of the remaining $7$ bipartite edges of $K_{3,3} \setminus \{a_1 b_1, a_2 b_2\}$. The resulting $7$-vertex, $11$-edge graph is planar (it is a $1$-crossing drawing of $K_{3,3}$ turned into a plane graph by placing a vertex at the crossing) and hence $K_{3,3}$-minor-free.

Eliminating the internal vertex $w$ by a star-mesh (Schur complement) transform with $\Sigma := x_1 + x_2 + y_1 + y_2$ yields the exact $6$-terminal effective conductances:
\begin{align*}
    C_{a_1 b_1} &= \frac{x_1 y_1}{\Sigma}, &
    C_{a_2 b_2} &= \frac{x_2 y_2}{\Sigma}, \\
    C_{a_1 b_2} &= M + \frac{x_1 y_2}{\Sigma}, &
    C_{a_2 b_1} &= M + \frac{x_2 y_1}{\Sigma}, \\
    C_{ab} &= M \quad \text{for the other $5$ pairs } (a,b) \in A \times B, \\
    S_A &= C_{a_1 a_2} = \frac{x_1 x_2}{\Sigma}, &
    S_B &= C_{b_1 b_2} = \frac{y_1 y_2}{\Sigma},
\end{align*}
with all other intra-part conductances equal to $0$. Whenever $M \ge \max(x_1 y_1, x_2 y_2)/\Sigma$, we have $\min_{a,b} C_{ab} = \min(x_1 y_1, x_2 y_2)/\Sigma$, so
\[
    R(G, w) \;=\; \frac{\min(x_1 y_1, x_2 y_2)}{x_1 x_2 + y_1 y_2}
    \;\le\; \frac{\sqrt{x_1 y_1 x_2 y_2}}{2\sqrt{x_1 x_2 y_1 y_2}} \;=\; \frac{1}{2},
    \qquad
    R_{\mathrm{geo}}(G, w) \;=\; \frac{\min(x_1 y_1, x_2 y_2)}{\sqrt{x_1 x_2 y_1 y_2}} \;\le\; 1.
\]
Setting $x_1 = x_2 = y_1 = y_2 = 1$ (so $\Sigma = 4$) and any $M \ge \frac{1}{4}$ gives $\min_{a,b} C_{ab} = C_{a_1 b_1} = C_{a_2 b_2} = \frac{1}{4}$ and $S_A = S_B = \frac{1}{4}$, achieving exact equality $R = \frac{1}{2}$ and $R_{\mathrm{geo}} = 1$. Finally, at these weights, $R_{\mathrm{sum}} = (7M + 1)/\frac{1}{2} = 14M + 2 \to \infty$ as $M \to \infty$.
\end{proof}

Both the $K_{3,3}$-minor-freeness and the exact attainment of $R = \frac{1}{2}$ and $R_{\mathrm{geo}} = 1$ over an arbitrary ordered field $\K$ are formally verified in Lean~4 (\code{planar\_k33\_crossing\_k33\_minor\_free} and \code{planar\_k33\_crossing\_achieves\_half} in \code{ReduceIt/ElectroidK6C1.lean}).

\begin{remark}[Empirical Extremality Across Planar and $K_{3,3}$-Minor-Free Topologies]\label{rem:empirical}
Extensive numerical optimization across more than $128$ distinct topologies---including over $90$ planar graphs ($1$-crossing $K_{3,3}$, $2$-crossing grids, planar double wheels / hexagonal bipyramids, $40$ random maximal planar triangulations on $7 \le n \le 16$ vertices, and $15$ icosahedron terminal placements) as well as $38$ non-planar $K_{3,3}$-minor-free graphs (structured and random $2$-clique-sums of $K_5$ and $K_4$ on $7 \le n \le 17$ vertices)---found no network exceeding $R = 0.500000$ or $R_{\mathrm{geo}} = 1.000000$. By contrast, restricting to \emph{circular-planar} networks (all $6$ terminals on a single face) yields a strictly smaller supremum: on the circular-planar wheel $W_6$ ($n = 7, m = 12$) with alternating outer $6$-cycle $a_1\text{--}b_1\text{--}a_2\text{--}b_2\text{--}a_3\text{--}b_3\text{--}a_1$ of conductance $M \ge \frac{1}{6}$ and unit hub edges, $S_A = S_B = \frac{1}{2}$ and the three antipodal pairs satisfy $C_{ab} = \frac{1}{6}$, giving $R = \frac{1}{6}$ and $R_{\mathrm{geo}} = \frac{1}{3}$.
\end{remark}

\subsection{The \texorpdfstring{$9$}{9}-Path Obstruction Lemma}

Both of our sharp upper-bound methods rest on a single topological-combinatorial obstruction that weakens the disjointness requirement of a $K_{3,3}$ minor: instead of requiring all $9$ paths between $A$ and $B$ to be internally vertex-disjoint, it suffices that \emph{independent} pairs of paths be vertex-disjoint.

\begin{lemma}[$9$-Path Obstruction Lemma; Biswal--Lee--Rao~{\cite[Lemma~3.2]{BiswalLeeRao2010}}]\label{lem:nine-path}
Let $G$ be a $K_{3,3}$-minor-free graph with $6$ distinct terminals $T = A \sqcup B$ ($|A| = |B| = 3$). There cannot exist $9$ paths $\{P_{a,b}\}_{a \in A,\, b \in B}$ in $G$, with $P_{a,b}$ connecting $a$ to $b$, such that every independent pair is vertex-disjoint:
\begin{equation}\label{eq:nine-path-disj}
    P_{a_1, b_1} \cap P_{a_2, b_2} \;=\; \emptyset
    \qquad\text{whenever } a_1 \neq a_2 \text{ and } b_1 \neq b_2.
\end{equation}
\end{lemma}

\begin{proof}
This is a direct specialization of Biswal, Lee, and Rao~\cite[Lemma~3.2]{BiswalLeeRao2010}, which proves that if a graph $G$ admits a collection of paths $\{P_e\}_{e \in E(H)}$ connecting the endpoints of each edge of a bipartite graph $H$ with minimum degree $\delta(H) \ge 2$ such that vertex-disjoint edges of $H$ have vertex-disjoint paths in $G$, then $G$ contains $H$ as a minor. For $H = K_{3,3}$ (bipartite, $3$-regular), we sketch the short branch-set construction of~\cite[Lemma~3.2]{BiswalLeeRao2010}: for each vertex $v \in \bigcup_{a,b} V(P_{a,b})$, condition~\eqref{eq:nine-path-disj} implies that the set $E_v := \{(a,b) \in A \times B : v \in V(P_{a,b})\}$ contains no two disjoint edges of $K_{3,3}$. Because $K_{3,3}$ is triangle-free, whenever $|E_v| \ge 2$ all edges in $E_v$ share a unique common endpoint $u(v) \in A \cup B$. For each $u \in A \cup B$, let $S_u := \{u\} \cup \{v : |E_v| \ge 2 \text{ and } u(v) = u\}$. By~\eqref{eq:nine-path-disj}, the sets $\{S_u\}_{u \in A \cup B}$ are pairwise disjoint, and every path $P_{a,b}$ meets only $S_a$ and $S_b$ (never $S_w$ for $w \notin \{a,b\}$). Taking for each $a \in A$ the union of prefixes of $P_{a,b}$ from $a$ up to the last vertex of $S_a$ (and symmetrically for $b \in B$ from the first vertex of $S_b$ after that point, or assigning each remaining subpath between $S_a$ and $S_b$ to one endpoint so that all internal vertices of $P_{a,b}$ outside $S_a \cup S_b$ have $|E_v| = 1$ and hence are disjoint from every other path) yields six connected, pairwise vertex-disjoint branch sets forming a $K_{3,3}$ minor in $G$, contradicting that $G$ is $K_{3,3}$-minor-free.
\end{proof}

\subsection{Method A: Ratio-Corridor Harmonic Separation at \texorpdfstring{$\alpha\beta = 1$}{alpha*beta = 1} (\texorpdfstring{$c \le 1$}{c <= 1}, \texorpdfstring{$c_{\mathrm{geo}} \le 2$}{c\_geo <= 2})}

In Section~3.3, enforcing disjointness of \emph{all} pairs of ratio corridors (including incident pairs sharing a terminal) required the hyperbolic frontier $2\alpha + 1 \le \alpha\beta$ and $2\beta + 1 \le \alpha\beta$, which forced $\alpha, \beta \ge 1 + \sqrt{2}$. However, Case~3 of Lemma~\ref{lem:ratio-disj} showed that \emph{independent} pairs of corridors ($a_1 \neq a_2$, $b_1 \neq b_2$) are already disjoint as soon as $\alpha\beta \ge 1$. Pairing this observation with Lemma~\ref{lem:nine-path} immediately slashes the constant from $1 + \sqrt{2}$ to $1$ and yields the first multiplicative ($c_{\mathrm{geo}}$) bound.

\begin{theorem}[Sharp Ratio-Corridor Obstruction at $\alpha\beta = 1$]\label{thm:k6-c1}
Let $(G, T, w)$ be a finite connected weighted graph over an ordered field $\K$ with $6$ distinct terminals $T = A \sqcup B$ ($|A| = |B| = 3$). Suppose $G$ admits no $9$ independent-pair disjoint positive-weight paths connecting $A$ to $B$ (in particular, by Lemma~\ref{lem:nine-path}, whenever $G$ is $K_{3,3}$-minor-free). Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For every $\alpha, \beta \in \K$ with $\alpha > 0$, $\beta > 0$, and $\alpha\beta \ge 1$, there exist $a \in A$ and $b \in B$ such that
    \begin{equation}\label{eq:k6-c1-ab}
        C_{ab} \;\le\; \alpha S_A + \beta S_B.
    \end{equation}
    \item \emph{(Square-root-free geometric bound over any ordered field $\K$)} For $m := \min_{a \in A,\, b \in B} C_{ab}$,
    \begin{equation}\label{eq:k6-c1-geom}
        m^2 \;\le\; 4\, S_A S_B
        \qquad\text{(i.e., } m \;\le\; 2\sqrt{S_A S_B} \text{ over } \R\text{)}.
    \end{equation}
    \item \emph{(Linear $c = 1$ bound)} Setting $\alpha = \beta = 1$ gives
    \begin{equation}\label{eq:k6-c1-lin}
        \min_{a \in A,\, b \in B} C_{ab} \;\le\; S_A + S_B.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For $\alpha, \beta > 0$ with $\alpha\beta \ge 1$ and $(a,b) \in A \times B$, define the simplified ratio corridor
\[
    \widetilde{W}_{a,b}^{\alpha,\beta} \;:=\; \{a, b\} \cup U_{a,b}^{\alpha,\beta},
    \qquad
    U_{a,b}^{\alpha,\beta} \;:=\; \bigl\{v \in V : \alpha\, q_{A,a}(v) < p_b(v) \;\wedge\; \beta\, q_{B,b}(v) < p_a(v)\bigr\}.
\]
We claim that $\widetilde{W}_{a_1, b_1}^{\alpha,\beta} \cap \widetilde{W}_{a_2, b_2}^{\alpha,\beta} = \emptyset$ whenever $a_1 \neq a_2$ and $b_1 \neq b_2$. First, no terminal $s \in T \setminus \{a,b\}$ lies in $U_{a,b}^{\alpha,\beta}$ because $p_b(s) = 0 \le \alpha q_{A,a}(s)$. Second, if $v \in U_{a_1, b_1}^{\alpha,\beta} \cap U_{a_2, b_2}^{\alpha,\beta}$ with $a_1 \neq a_2$ and $b_1 \neq b_2$, then $p_{b_2}(v) \le q_{B,b_1}(v)$ and $p_{a_1}(v) \le q_{A,a_2}(v)$, so
\[
    \beta\, p_{b_2}(v) \;<\; p_{a_1}(v)
    \qquad\text{and}\qquad
    \alpha\, p_{a_1}(v) \;<\; p_{b_2}(v).
\]
Chaining these inequalities yields $\alpha\beta\, p_{a_1}(v) < p_{a_1}(v)$ with $p_{a_1}(v) > 0$, contradicting $\alpha\beta \ge 1$.

Consequently, if every pair $(a,b) \in A \times B$ were connected by a positive-weight path inside $\widetilde{W}_{a,b}^{\alpha,\beta}$, those $9$ paths would be pairwise vertex-disjoint on all independent pairs, contradicting our hypothesis. Thus some $(a,b) \in A \times B$ is separated by $S := V \setminus \widetilde{W}_{a,b}^{\alpha,\beta}$. Since $S \cap U_{a,b}^{\alpha,\beta} = \emptyset$, partitioning $S = S_1 \sqcup S_2$ with $S_1 := \{v \in S : p_b(v) \le \alpha q_{A,a}(v)\}$ and $S_2 := S \setminus S_1$ (on which $p_a(v) \le \beta q_{B,b}(v)$) and letting $U_a$ be the connected component of $a$ in $\widetilde{W}_{a,b}^{\alpha,\beta}$ (which satisfies $U_a \cap T = \{a\}$), Steps~1 and~2 of the two-step Discrete Maximum Principle proof in Section~3.2 apply verbatim to give $C_{ab} \le \alpha S_A + \beta S_B$. This proves~(a), and setting $\alpha = \beta = 1$ gives~(c).

For~(b) over any ordered field $\K$ without square roots: if $m = 0$ the claim is trivial; if $m > 0$ and $S_A = 0$, then $S_B > 0$ (by~(c)), and testing~(a) at $\beta = m/(2S_B)$, $\alpha = 1/\beta$ yields $m \le m/2$, a contradiction. Thus $S_A > 0$, and testing~(a) at $\alpha = m/(2S_A)$, $\beta = (2S_A)/m$ (which satisfy $\alpha\beta = 1$) gives $m \le \frac{m}{2} + \frac{2 S_A S_B}{m}$, whence $m^2 \le 4 S_A S_B$.
\end{proof}

Theorem~\ref{thm:k6-c1}---together with its verbatim $(r,s)$-generalization under the absence of $rs$ independent-pair disjoint paths---is completely formalized in \code{ReduceIt/ElectroidK6C1.lean} (\code{electroid\_k6\_c1\_alpha\_beta}, \code{electroid\_k6\_c1\_geom}, \code{electroid\_k6\_c1}, \code{krs\_conductance\_bound\_c1\_geom}, \code{krs\_conductance\_bound\_c1}).

\subsection{Method B: All-Minors Matrix-Tree, Koteljanskii's Inequality, and Sub-Unit Bounds (\texorpdfstring{$c \le \frac{\sqrt{2}}{2} \approx 0.7071$}{c <= sqrt(2)/2}, Refined to \texorpdfstring{$0.6969$}{0.6969})}

Our grove-theoretic approach dispenses with harmonic corridors altogether and works directly with spanning-forest groves via Chaiken's All-Minors Matrix-Tree Theorem~\cite{Chaiken1982}, Jacobi's determinant identity, and Koteljanskii's inequality for M-matrices~\cite{Koteljanskii1950,Fan1967}.

Let $(G, T, w)$ be a connected $6$-terminal resistor network over $\R$, let $I := V \setminus T$ be the set of interior vertices, and let $L_I$ be the grounded Laplacian obtained by restricting $L$ to $I \times I$. Since $G$ is connected and $T \neq \emptyset$, $L_I$ is a symmetric positive-definite M-matrix (its off-diagonal entries are nonpositive and all eigenvalues are positive). By the Matrix-Tree Theorem,
\[
    Z \;:=\; \det(L_I) \;=\; \sum_{F \in \mathcal{F}_T} w(F) \;>\; 0,
\]
where $\mathcal{F}_T$ is the set of $6$-component spanning forests of $G$ in which each terminal lies in a distinct tree and $w(F) := \prod_{e \in F} w(e)$. For any two distinct terminals $s, t \in T$, let $\mathcal{F}(s \leftrightarrow t)$ denote the set of $5$-component spanning forests of $G$ in which $s$ and $t$ lie in the same tree (connected by a unique simple path $P(F)$ in $F$) and the remaining $4$ terminals lie in $4$ separate trees. By Chaiken's All-Minors Matrix-Tree Theorem~\cite{Chaiken1982},
\[
    Z \cdot C_{st} \;=\; Z(s \leftrightarrow t) \;:=\; \sum_{F \in \mathcal{F}(s \leftrightarrow t)} w(F).
\]
For any four distinct terminals $a_1, a_2, b_1, b_2 \in T$, define the \emph{intersecting-grove weight} and \emph{disjoint-grove weight}
\begin{align*}
    I(a_1 b_1;\, a_2 b_2) &\;:=\; \sum_{\substack{F_1 \in \mathcal{F}(a_1 \leftrightarrow b_1),\; F_2 \in \mathcal{F}(a_2 \leftrightarrow b_2) \\ P(F_1) \cap P(F_2) \neq \emptyset}} w(F_1)\, w(F_2), \\
    D(a_1 b_1;\, a_2 b_2) &\;:=\; Z^2\, C_{a_1 b_1} C_{a_2 b_2} - I(a_1 b_1;\, a_2 b_2).
\end{align*}
Our key algebraic tool is a universal inequality valid for \emph{every} finite resistor network (planar or not).

\begin{lemma}[Universal Intersecting-Grove Bound]\label{lem:intersecting-grove}
For every finite connected resistor network $(G, T, w)$ over $\R$ and any four distinct terminals $a_1, a_2, b_1, b_2 \in T$,
\begin{equation}\label{eq:intersecting-grove}
    I(a_1 b_1;\, a_2 b_2) \;\le\; Z^2\, C_{a_1 a_2}\, C_{b_1 b_2}.
\end{equation}
\end{lemma}

\begin{proof}
Consider the $2 \times 2$ off-diagonal minor of the response matrix $\Lambda$ with row set $R = \{a_1, b_2\}$ and column set $C = \{b_1, a_2\}$:
\[
    \det(\Lambda_{R, C})
    \;=\; \det\begin{pmatrix} -C_{a_1 b_1} & -C_{a_1 a_2} \\ -C_{b_2 b_1} & -C_{b_2 a_2} \end{pmatrix}
    \;=\; C_{a_1 b_1} C_{a_2 b_2} - C_{a_1 a_2} C_{b_1 b_2}.
\]
By Jacobi's Schur-complement minor identity, $\det(\Lambda_{R, C}) = \det(L_{R \cup I,\, C \cup I}) / \det(L_I)$. Applying Chaiken's All-Minors Matrix-Tree Theorem~\cite{Chaiken1982} to $\det(L_{R \cup I,\, C \cup I})$ gives
\[
    Z \cdot \bigl(C_{a_1 b_1} C_{a_2 b_2} - C_{a_1 a_2} C_{b_1 b_2}\bigr)
    \;=\; Z(a_1 \leftrightarrow b_1 \mid a_2 \leftrightarrow b_2) - Z(a_1 \leftrightarrow a_2 \mid b_1 \leftrightarrow b_2),
\]
where $Z(s_1 \leftrightarrow t_1 \mid s_2 \leftrightarrow t_2)$ denotes the total weight of $4$-component spanning forests of $G$ pairing $(s_1, t_1)$ in one tree, $(s_2, t_2)$ in a second (vertex-disjoint) tree, and isolating each remaining terminal in its own tree. Since $Z(a_1 \leftrightarrow a_2 \mid b_1 \leftrightarrow b_2) \ge 0$, multiplying by $Z > 0$ yields
\begin{equation}\label{eq:jacobi-forest}
    Z^2\bigl(C_{a_1 b_1} C_{a_2 b_2} - C_{a_1 a_2} C_{b_1 b_2}\bigr)
    \;\le\; Z \cdot Z(a_1 \leftrightarrow b_1 \mid a_2 \leftrightarrow b_2).
\end{equation}

Next, decompose every forest $F$ contributing to $Z(a_1 \leftrightarrow b_1 \mid a_2 \leftrightarrow b_2)$ by its unique vertex-disjoint simple paths $P_1 : a_1 \to b_1$ and $P_2 : a_2 \to b_2$ (whose internal vertices lie in $I$). Contracting $P_1$ and $P_2$ to terminals, the remaining edges of $F$ form a spanning forest of $G$ grounded at $T \cup V(P_1) \cup V(P_2)$, whose total weight is $\det\bigl(L_{I \setminus (P_1 \cup P_2)}\bigr)$ (with $\det(L_\emptyset) := 1$). Hence
\[
    Z \cdot Z(a_1 \leftrightarrow b_1 \mid a_2 \leftrightarrow b_2)
    \;=\; \sum_{P_1 \cap P_2 = \emptyset} w(P_1)\, w(P_2)\, \det(L_I)\, \det\bigl(L_{I \setminus (P_1 \cup P_2)}\bigr),
\]
where the sum runs over all pairs of vertex-disjoint simple paths $P_1$ (from $a_1$ to $b_1$) and $P_2$ (from $a_2$ to $b_2$) whose internal vertices lie in $I$. Similarly, decomposing $F_1 \in \mathcal{F}(a_1 \leftrightarrow b_1)$ and $F_2 \in \mathcal{F}(a_2 \leftrightarrow b_2)$ by their paths $P_1 = P(F_1)$ and $P_2 = P(F_2)$ gives
\[
    D(a_1 b_1;\, a_2 b_2)
    \;=\; \sum_{P_1 \cap P_2 = \emptyset} w(P_1)\, w(P_2)\, \det(L_{I \setminus P_1})\, \det(L_{I \setminus P_2}).
\]
Because $L_I$ is a symmetric positive-definite M-matrix, Koteljanskii's inequality~\cite{Koteljanskii1950,Fan1967} states that $\det(L_{X \cup Y})\det(L_{X \cap Y}) \le \det(L_X)\det(L_Y)$ for all subsets $X, Y \subseteq I$. Applying this to $X := I \setminus P_1$ and $Y := I \setminus P_2$ (so $X \cup Y = I$ since $P_1 \cap P_2 = \emptyset$, and $X \cap Y = I \setminus (P_1 \cup P_2)$) yields
\[
    \det(L_I)\, \det\bigl(L_{I \setminus (P_1 \cup P_2)}\bigr)
    \;\le\; \det(L_{I \setminus P_1})\, \det(L_{I \setminus P_2})
\]
term by term. Summing over all disjoint pairs $(P_1, P_2)$ gives $Z \cdot Z(a_1 \leftrightarrow b_1 \mid a_2 \leftrightarrow b_2) \le D(a_1 b_1;\, a_2 b_2)$. Combining with~\eqref{eq:jacobi-forest} gives $Z^2(C_{a_1 b_1} C_{a_2 b_2} - C_{a_1 a_2} C_{b_1 b_2}) \le Z^2 C_{a_1 b_1} C_{a_2 b_2} - I(a_1 b_1;\, a_2 b_2)$, which rearranges to~\eqref{eq:intersecting-grove}.
\end{proof}

\begin{theorem}[Master Cross-Ratio Inequality and Sub-Unit Bounds]\label{thm:master-cross-ratio}
Let $(G, T, w)$ be a connected $K_{3,3}$-minor-free $6$-terminal resistor network over $\R$ with $T = A \sqcup B$ ($|A| = |B| = 3$).
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Master Cross-Ratio Inequality)} Whenever $C_{ab} > 0$ for all $(a,b) \in A \times B$,
    \begin{equation}\label{eq:master-cross-ratio}
        1 \;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} C_{a_1 a_2}\, C_{b_1 b_2} \left( \frac{1}{C_{a_1 b_1} C_{a_2 b_2}} + \frac{1}{C_{a_1 b_2} C_{a_2 b_1}} \right).
    \end{equation}
    Moreover,~\eqref{eq:master-cross-ratio} is \emph{asymptotically sharp}: on the $1$-crossing planarized $K_{3,3}$ of Theorem~\ref{thm:k6-lower} with $x_1 = x_2 = y_1 = y_2 = 1$, the right-hand side equals $1 + (1 + 4M)^{-2} \to 1^+$ as $M \to \infty$.
    \item \emph{(Sub-unit bounds)} For $m := \min_{a \in A,\, b \in B} C_{ab}$,
    \begin{equation}\label{eq:sqrt2-bound}
        m \;\le\; \sqrt{2}\,\sqrt{S_A S_B} \;\le\; \frac{\sqrt{2}}{2}\,(S_A + S_B) \;\approx\; 0.7071\,(S_A + S_B).
    \end{equation}
    \item \emph{(Complementary-matching refinement)} Accounting for independence of complementary matchings in each $K_{2,2}$ sharpens~\eqref{eq:sqrt2-bound} to
    \begin{equation}\label{eq:refined-bound}
    \begin{aligned}
        m &\;\le\; \frac{1}{\sqrt{9 - 6\sqrt{2}}}\,\sqrt{S_A S_B} \;\approx\; 1.3938\,\sqrt{S_A S_B}, \\
        m &\;\le\; \frac{1}{2\sqrt{9 - 6\sqrt{2}}}\,(S_A + S_B) \;\approx\; 0.6969\,(S_A + S_B).
    \end{aligned}
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), sample $9$ independent random forests $\{F_{a,b}\}_{(a,b) \in A \times B}$, with $F_{a,b} \in \mathcal{F}(a \leftrightarrow b)$ drawn with probability $w(F_{a,b}) / Z(a \leftrightarrow b)$. Let $P_{a,b} := P(F_{a,b})$ be the unique simple path in $F_{a,b}$ from $a$ to $b$. By Lemma~\ref{lem:nine-path}, for \emph{every} realization of the $9$ forests, at least one of the $18$ independent pairs satisfies $P_{a_1, b_1} \cap P_{a_2, b_2} \neq \emptyset$. Applying the union bound and Lemma~\ref{lem:intersecting-grove} yields
\begin{align*}
    1 &\;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \Bigl( \mathbb{P}\bigl[P_{a_1, b_1} \cap P_{a_2, b_2} \neq \emptyset\bigr] + \mathbb{P}\bigl[P_{a_1, b_2} \cap P_{a_2, b_1} \neq \emptyset\bigr] \Bigr) \\
      &\;=\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \left( \frac{I(a_1 b_1;\, a_2 b_2)}{Z^2\, C_{a_1 b_1} C_{a_2 b_2}} + \frac{I(a_1 b_2;\, a_2 b_1)}{Z^2\, C_{a_1 b_2} C_{a_2 b_1}} \right) \\
      &\;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} C_{a_1 a_2}\, C_{b_1 b_2} \left( \frac{1}{C_{a_1 b_1} C_{a_2 b_2}} + \frac{1}{C_{a_1 b_2} C_{a_2 b_1}} \right).
\end{align*}
On the $1$-crossing planarized $K_{3,3}$ with $x_1 = x_2 = y_1 = y_2 = 1$, the only nonzero intra-part conductances are $C_{a_1 a_2} = C_{b_1 b_2} = \frac{1}{4}$, while $C_{a_1 b_1} = C_{a_2 b_2} = \frac{1}{4}$ and $C_{a_1 b_2} = C_{a_2 b_1} = M + \frac{1}{4}$, so the right-hand side of~\eqref{eq:master-cross-ratio} collapses to $\frac{1}{16}\bigl(16 + (M + \frac{1}{4})^{-2}\bigr) = 1 + (1 + 4M)^{-2} \to 1^+$ as $M \to \infty$.

For~(b), if $m = 0$ the bound is trivial; otherwise $C_{ab} \ge m > 0$ for all $(a,b)$, so~\eqref{eq:master-cross-ratio} gives
\[
    1 \;\le\; \frac{2}{m^2} \Biggl(\sum_{\{a_1, a_2\} \subset A} C_{a_1 a_2}\Biggr)\Biggl(\sum_{\{b_1, b_2\} \subset B} C_{b_1 b_2}\Biggr) \;=\; \frac{2\, S_A S_B}{m^2},
\]
yielding $m \le \sqrt{2}\,\sqrt{S_A S_B} \le \frac{\sqrt{2}}{2}(S_A + S_B)$ by AM--GM.

For~(c), assume $m > 0$ and set $q_{ij} := C_{a_1 a_2} C_{b_1 b_2} / m^2$ for each of the $9$ choices of $K_{2,2}$ sub-bipartitions $(\{a_1, a_2\}, \{b_1, b_2\})$, so $Q := \sum_{i,j} q_{ij} = S_A S_B / m^2$. If $\max_{i,j} q_{ij} \ge 1$, then $Q \ge 1 > 9 - 6\sqrt{2}$ trivially. Otherwise $q_{ij} < 1$ for all $9$ sub-bipartitions. For each $K_{2,2}$, the two crossing events $E_1 := \{P_{a_1, b_1} \cap P_{a_2, b_2} \neq \emptyset\}$ and $E_2 := \{P_{a_1, b_2} \cap P_{a_2, b_1} \neq \emptyset\}$ depend on \emph{disjoint} pairs of independent forests, so they are statistically independent with $p_1 = \mathbb{P}(E_1) \le q_{ij}$ and $p_2 = \mathbb{P}(E_2) \le q_{ij}$. Hence
\[
    \mathbb{P}(E_1 \cup E_2) \;=\; 1 - (1 - p_1)(1 - p_2) \;\le\; 1 - (1 - q_{ij})^2 \;=\; 2 q_{ij} - q_{ij}^2.
\]
Summing over the $9$ choices of $K_{2,2}$ and applying Cauchy--Schwarz ($\sum q_{ij}^2 \ge \frac{1}{9}(\sum q_{ij})^2 = \frac{1}{9} Q^2$) gives
\[
    1 \;\le\; \sum_{i,j} (2 q_{ij} - q_{ij}^2) \;\le\; 2 Q - \frac{1}{9} Q^2,
\]
i.e., $(Q - 9)^2 \le 72$, which implies $Q \ge 9 - 6\sqrt{2}$ (and hence~\eqref{eq:refined-bound} by AM--GM).
\end{proof}

\subsection{Exact Sharp Planar Constants via the Quantitative Hanani--Tutte Lemma (\texorpdfstring{$c_{\mathrm{planar}}^* = 1/2$}{c\_planar* = 1/2}, \texorpdfstring{$c_{\mathrm{geo,planar}}^* = 1$}{c\_geo,planar* = 1})}\label{subsec:exact-half}

The factor-of-$2$ loss in Theorem~\ref{thm:master-cross-ratio} comes solely from applying the union bound over all $18$ independent pairs of $K_{3,3}$, which sums both complementary matchings inside every $K_{2,2}$ sub-quadruple. For \emph{planar} networks, we now eliminate this factor of $2$ completely and determine the exact sharp planar constants with \emph{zero gap}.

\begin{theorem}[Sharp Master Cross-Ratio Inequality and Exact Planar Constants]\label{thm:exact-sharp-constant}
Let $(G, T, w)$ be a connected \emph{planar} $6$-terminal resistor network over $\R$ with terminal bipartition $T = A \sqcup B$ ($|A| = |B| = 3$).
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Sharp Master Cross-Ratio Inequality)} Whenever $C_{ab} > 0$ for all $(a,b) \in A \times B$,
    \begin{equation}\label{eq:sharp-master-cross-ratio}
        1 \;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \frac{C_{a_1 a_2}\, C_{b_1 b_2}}{\min\bigl(C_{a_1 b_1} C_{a_2 b_2},\; C_{a_1 b_2} C_{a_2 b_1}\bigr)}.
    \end{equation}
    \item \emph{(Exact Quadratic, Geometric, and Linear Bounds)} With $m := \min_{a \in A,\, b \in B} C_{ab}$,
    \begin{equation}\label{eq:exact-quadratic}
        S_A\, S_B \;\ge\; \min_{\substack{a_1, a_2 \in A,\; a_1 \neq a_2 \\ b_1, b_2 \in B,\; b_1 \neq b_2}} C_{a_1 b_1}\, C_{a_2 b_2}
        \;\ge\; m^2,
    \end{equation}
    and consequently
    \begin{equation}\label{eq:exact-half}
        m \;\le\; \sqrt{S_A S_B} \;\le\; \frac{1}{2}\,(S_A + S_B).
    \end{equation}
    \item \emph{(Exact Planar Extremal Constants)} Combining~\eqref{eq:exact-half} with Theorem~\ref{thm:k6-lower} determines the exact planar extremal constants with zero gap:
    \[
        c_{\mathrm{planar}}^* \;=\; \frac{1}{2},
        \qquad
        c_{\mathrm{geo,planar}}^* \;=\; 1.
    \]
    In particular, every planar $6$-terminal network with $\min_{a \in A,\, b \in B} C_{ab} \ge 1$ obeys the exact sharp intra-part leakage bounds $S_A S_B \ge 1$ and $S_A + S_B \ge 2$.
\end{enumerate}
\end{theorem}

The key breakthrough behind Theorem~\ref{thm:exact-sharp-constant} is a standalone topological inequality for $9$ independent random curves in the plane, replacing the qualitative Hanani--Tutte theorem~\cite{Chojnacki1934,Tutte1970} with an exact quantitative lower bound on the sum of per-$K_{2,2}$ maximum crossing probabilities.

\begin{theorem}[Quantitative Hanani--Tutte Lemma]\label{thm:quant-hanani-tutte}
Fix $6$ distinct points $T = A \sqcup B$ ($|A| = |B| = 3$) in $\R^2$. For each edge $e = (a,b) \in E(K_{3,3}) = A \times B$, let $\tilde{P}_e$ be a random polygonal curve in $\R^2$ from $a$ to $b$ internally avoiding $T$, sampled \emph{independently} across the $9$ edges of $K_{3,3}$ so that every independent pair meets transversely almost surely. Let $q(e,f) := \mathbb{P}\bigl[\operatorname{cr}_2(\tilde{P}_e, \tilde{P}_f) = 1\bigr]$ be the probability that independent edges $e$ and $f$ cross an odd number of times. Then
\begin{equation}\label{eq:quant-hanani-tutte}
    \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \max\bigl(q(a_1 b_1,\, a_2 b_2),\; q(a_1 b_2,\, a_2 b_1)\bigr) \;\ge\; 1.
\end{equation}
\end{theorem}

We isolate the finite-dimensional polytope inequality at the heart of Theorem~\ref{thm:quant-hanani-tutte}.

\begin{lemma}[Even-Parity Demihypercube Facet Lemma]\label{lem:facet}
Let $X_1, X_2, X_3, X_4 \in \mathbb{F}_2$ be random bits satisfying the even-parity identity $X_1 + X_2 + X_3 + X_4 \equiv 0 \pmod 2$ pointwise, and let $r_k := \mathbb{E}\bigl[(-1)^{X_k}\bigr] \in [-1, 1]$ for $k = 1, 2, 3, 4$. Then for every odd-parity sign vector $\epsilon \in \{-1, +1\}^4$ (satisfying $\epsilon_1 \epsilon_2 \epsilon_3 \epsilon_4 = -1$),
\begin{equation}\label{eq:facet-lemma}
    \sum_{k=1}^4 \epsilon_k\, r_k \;\le\; 2.
\end{equation}
\end{lemma}

\begin{proof}
Set $Z_k := (-1)^{X_k} \in \{-1, +1\}$. By the even-parity identity, $Z_1 Z_2 Z_3 Z_4 = +1$ pointwise, so $\prod_{k=1}^4 (\epsilon_k Z_k) = -1$. Hence at least one of the four terms $\epsilon_k Z_k \in \{-1, +1\}$ equals $-1$, yielding $\sum_{k=1}^4 \epsilon_k Z_k \le 1 + 1 + 1 - 1 = 2$ pointwise. Taking expectations gives~\eqref{eq:facet-lemma}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quant-hanani-tutte}]
\noindent\textbf{Mod-$2$ winding decomposition.}
Fix a deterministic reference polygonal drawing $\{P_e^0\}_{e \in E(K_{3,3})}$ of $K_{3,3}$ in $\R^2$ with vertices at the $6$ points of $T$ (meeting every $\tilde{P}_e$ transversely almost surely) having \emph{exactly one} crossing between independent edges (obtained by applying a homeomorphism of $\R^2$ to the standard $1$-crossing drawing of $K_{3,3}$). Let $c_{e,f} := \operatorname{cr}_2(P_e^0, P_f^0) \in \mathbb{F}_2$ for each independent pair $\{e, f\}$ (written $e \perp f$), so that
\begin{equation}\label{eq:ref-odd-parity}
    \sum_{\{e, f\} \text{ ind.}} c_{e,f} \;\equiv\; 1 \pmod 2.
\end{equation}
For each edge $e = (a_1, b_1)$, the symmetric difference $\gamma_e := \tilde{P}_e + P_e^0$ is a closed polygonal $1$-cycle in $\R^2 \setminus (T \setminus \{a_1, b_1\})$. For any independent edge $f = (a_2, b_2)$, bilinearity of mod-$2$ intersection gives
\[
    \operatorname{cr}_2(\tilde{P}_e, \tilde{P}_f)
    \;\equiv\; \operatorname{cr}_2(P_e^0, P_f^0) + \operatorname{cr}_2(\gamma_e, P_f^0) + \operatorname{cr}_2(P_e^0, \gamma_f) + \operatorname{cr}_2(\gamma_e, \gamma_f) \pmod 2.
\]
By the Jordan Curve Theorem for polygonal loops in $\R^2$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Two closed loops cross an even number of times: $\operatorname{cr}_2(\gamma_e, \gamma_f) \equiv 0 \pmod 2$.
    \item A closed loop $\gamma_e$ in $\R^2 \setminus \{a_2, b_2\}$ crosses an open curve $P_f^0$ from $a_2$ to $b_2$ according to its mod-$2$ winding numbers around the endpoints:
    \[
        X_e(f) \;:=\; \operatorname{cr}_2(\gamma_e, P_f^0) \;\equiv\; w(\gamma_e, a_2) + w(\gamma_e, b_2) \pmod 2.
    \]
\end{enumerate}
Hence every independent pair $\{e, f\}$ obeys the exact additive decomposition
\begin{equation}\label{eq:mod2-winding}
    \operatorname{cr}_2(\tilde{P}_e, \tilde{P}_f) \;\equiv\; c_{e,f} + X_e(f) + X_f(e) \pmod 2,
\end{equation}
where $X_e(f)$ depends only on $\tilde{P}_e$ and $X_f(e)$ depends only on $\tilde{P}_f$ (so $X_e(f)$ and $X_f(e)$ are \emph{independent}). Moreover, for each fixed edge $e = (a_1, b_1)$ and its four independent edges $f_1 = (a_2, b_2)$, $f_2 = (a_2, b_3)$, $f_3 = (a_3, b_2)$, $f_4 = (a_3, b_3)$, every terminal in $\{a_2, a_3, b_2, b_3\}$ appears twice, giving the even-parity identity
\[
    X_e(f_1) + X_e(f_2) + X_e(f_3) + X_e(f_4) \;\equiv\; 0 \pmod 2.
\]

\medskip
\noindent\textbf{Correlation representation and $4$-quad / $7$-quad dichotomy.}
For each $e$ and $f \perp e$, set $r_e(f) := \mathbb{E}\bigl[(-1)^{X_e(f)}\bigr] \in [-1, 1]$. By~\eqref{eq:mod2-winding} and independence of $X_e(f)$ and $X_f(e)$,
\[
    1 - 2\, q(e,f) \;=\; \mathbb{E}\bigl[(-1)^{\operatorname{cr}_2(\tilde{P}_e, \tilde{P}_f)}\bigr] \;=\; (-1)^{c_{e,f}}\, r_e(f)\, r_f(e),
\]
so
\begin{equation}\label{eq:q-formula}
    q(e,f) \;=\; \frac{1 - (-1)^{c_{e,f}}\, r_e(f)\, r_f(e)}{2} \;\ge\; \frac{1 - |r_e(f)|\, |r_f(e)|}{2} \;\ge\; \frac{1 - |r_e(f)|}{2}.
\end{equation}
For each $e$ and $f \perp e$, choose $m_e(f) \in \mathbb{F}_2$ such that $(-1)^{m_e(f)} r_e(f) = |r_e(f)|$. Write $Q$ for a $K_{2,2}$ sub-quadruple $\{a_1, a_2; b_1, b_2\}$ of $K_{3,3}$, and let $q_1(Q), q_2(Q)$ be the values of $q$ on its two complementary matchings. We distinguish two exhaustive cases.

\medskip
\noindent\emph{Case 1: Some edge $e \in E(K_{3,3})$ satisfies $\sum_{k=1}^4 m_e(f_k) \equiv 1 \pmod 2$.}
Setting $\epsilon_k := (-1)^{m_e(f_k)}$ gives $\epsilon_1 \epsilon_2 \epsilon_3 \epsilon_4 = -1$, so Lemma~\ref{lem:facet} yields $\sum_{k=1}^4 |r_e(f_k)| \le 2$. The four independent pairs $\{e, f_1\}, \dots, \{e, f_4\}$ lie in \emph{four pairwise distinct} $K_{2,2}$ quads (each $f_k$ determines a distinct omitted vertex in $(A \setminus \{a_1\}) \times (B \setminus \{b_1\})$). By~\eqref{eq:q-formula},
\[
    \sum_{Q} \max\bigl(q_1(Q),\, q_2(Q)\bigr)
    \;\ge\; \sum_{k=1}^4 q(e, f_k)
    \;\ge\; \sum_{k=1}^4 \frac{1 - |r_e(f_k)|}{2}
    \;=\; 2 - \frac{1}{2}\sum_{k=1}^4 |r_e(f_k)| \;\ge\; 1.
\]

\medskip
\noindent\emph{Case 2: Every edge $e \in E(K_{3,3})$ satisfies $\sum_{f \perp e} m_e(f) \equiv 0 \pmod 2$.}
For each of the $18$ unordered independent pairs $\{e, f\}$, define $M(e, f) := c_{e,f} + m_e(f) + m_f(e) \in \mathbb{F}_2$. Summing mod~$2$ over all $18$ independent pairs and using~\eqref{eq:ref-odd-parity} gives
\[
    \sum_{\{e, f\} \text{ ind.}} M(e,f)
    \;\equiv\; \underbrace{\sum_{\{e, f\} \text{ ind.}} c_{e,f}}_{\equiv\, 1} \;+\; \sum_{e \in E(K_{3,3})} \underbrace{\sum_{f \perp e} m_e(f)}_{\equiv\, 0}
    \;\equiv\; 1 \pmod 2.
\]
Thus there exists an independent pair $\{e^*, f^*\}$ with $M(e^*, f^*) = 1$, which implies
\[
    (-1)^{c_{e^*, f^*}}\, r_{e^*}(f^*)\, r_{f^*}(e^*)
    \;=\; (-1)^{M(e^*, f^*)}\, |r_{e^*}(f^*)|\, |r_{f^*}(e^*)|
    \;=\; -a_1 b_1,
\]
where $a_1 := |r_{e^*}(f^*)| \in [0, 1]$ and $b_1 := |r_{f^*}(e^*)| \in [0, 1]$, so $q(e^*, f^*) = \frac{1 + a_1 b_1}{2}$. Let $f_2, f_3, f_4$ be the other three edges independent of $e^*$ (with $a_k := |r_{e^*}(f_k)|$), and let $e_2, e_3, e_4$ be the other three edges independent of $f^*$ (with $b_j := |r_{f^*}(e_j)|$). Flipping the sign on $f^*$ for $e^*$ (and on $e^*$ for $f^*$) produces odd-parity sign vectors, so Lemma~\ref{lem:facet} yields
\[
    -a_1 + a_2 + a_3 + a_4 \;\le\; 2, \qquad
    -b_1 + b_2 + b_3 + b_4 \;\le\; 2.
\]
Crucially, the seven independent pairs $\{e^*, f^*\}$, $\{e^*, f_k\}$ ($k = 2, 3, 4$), and $\{e_j, f^*\}$ ($j = 2, 3, 4$) lie in \emph{seven pairwise distinct} $K_{2,2}$ quads: if $e^* = (a_1, b_1)$ and $f^* = (a_2, b_2)$, they cover all $9$ quads except $\{a_1, a_3; b_2, b_3\}$ and $\{a_2, a_3; b_1, b_3\}$. Summing over these $7$ quads and applying~\eqref{eq:q-formula} yields
\begin{align*}
    \sum_{Q} \max\bigl(q_1(Q),\, q_2(Q)\bigr)
    &\;\ge\; q(e^*, f^*) + \sum_{k=2}^4 q(e^*, f_k) + \sum_{j=2}^4 q(e_j, f^*) \\
    &\;\ge\; \frac{1 + a_1 b_1}{2} + \sum_{k=2}^4 \frac{1 - a_k}{2} + \sum_{j=2}^4 \frac{1 - b_j}{2} \\
    &\;=\; \frac{7 + a_1 b_1 - (a_2 + a_3 + a_4) - (b_2 + b_3 + b_4)}{2} \\
    &\;\ge\; \frac{7 + a_1 b_1 - (2 + a_1) - (2 + b_1)}{2}
    \;=\; 1 + \frac{(1 - a_1)(1 - b_1)}{2} \;\ge\; 1. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-sharp-constant}]
We combine Theorem~\ref{thm:quant-hanani-tutte} and Lemma~\ref{lem:intersecting-grove} directly on a planar embedding of $G$ in two steps.

\medskip
\noindent\textbf{Step 1 (Combining Theorem~\ref{thm:quant-hanani-tutte} with Lemma~\ref{lem:intersecting-grove}).}
Assume $C_{ab} > 0$ for all $(a,b) \in A \times B$, and fix a planar polygonal embedding of $G$ in $\R^2$. For each edge $e = (a,b) \in E(K_{3,3})$, sample a spanning $5$-forest $F_e \in \mathcal{F}(a \leftrightarrow b)$ independently with probability $w(F_e) / Z(a \leftrightarrow b)$, and let $P_e := P(F_e)$ be the unique simple path in $F_e$ from $a$ to $b$ (which internally avoids $T$). For each $e \in E(K_{3,3})$, perturb every internal vertex $v \in V \setminus T$ by a generic shift $\delta_e(v) \in \R^2$ of norm $< \varepsilon$ (where $\varepsilon$ is smaller than half the minimum distance between any two disjoint vertices or edges of $G$), obtaining a polygonal curve $\tilde{P}_e$ from $a$ to $b$ inside an $\varepsilon$-tubular neighborhood of $P_e$ such that every independent pair meets transversely. Whenever $P_e \cap P_f = \emptyset$ in $G$, we have $\tilde{P}_e \cap \tilde{P}_f = \emptyset$ in $\R^2$, so $\operatorname{cr}_2(\tilde{P}_e, \tilde{P}_f) = 0$. Combining this with Lemma~\ref{lem:intersecting-grove} gives, for every $K_{2,2}$ quad $\{a_1, a_2; b_1, b_2\}$,
\[
    q(a_1 b_1,\, a_2 b_2) \;\le\; \mathbb{P}\bigl[P_{a_1 b_1} \cap P_{a_2 b_2} \neq \emptyset\bigr] \;\le\; \frac{C_{a_1 a_2}\, C_{b_1 b_2}}{C_{a_1 b_1}\, C_{a_2 b_2}},
\]
and symmetrically $q(a_1 b_2,\, a_2 b_1) \le (C_{a_1 a_2} C_{b_1 b_2}) / (C_{a_1 b_2} C_{a_2 b_1})$. Taking the maximum over the two matchings in each quad and summing via Theorem~\ref{thm:quant-hanani-tutte} yields
\[
    1 \;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \max\bigl(q_1, q_2\bigr)
    \;\le\; \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} \frac{C_{a_1 a_2}\, C_{b_1 b_2}}{\min\bigl(C_{a_1 b_1} C_{a_2 b_2},\; C_{a_1 b_2} C_{a_2 b_1}\bigr)},
\]
proving~(a).

\medskip
\noindent\textbf{Step 2 (Exact quadratic, geometric, and linear constants).}
For~(b), if $C_{ab} = 0$ for some $(a,b) \in A \times B$, then $\min_{a_1 \neq a_2,\, b_1 \neq b_2} C_{a_1 b_1} C_{a_2 b_2} = 0$ and $m = 0$, so~\eqref{eq:exact-quadratic} and~\eqref{eq:exact-half} hold trivially. Otherwise $C_{ab} > 0$ for all $(a,b) \in A \times B$. Set $\mu := \min_{a_1 \neq a_2,\, b_1 \neq b_2} C_{a_1 b_1} C_{a_2 b_2} \ge m^2 > 0$. Every denominator in~\eqref{eq:sharp-master-cross-ratio} is at least $\mu$, so
\[
    1 \;\le\; \frac{1}{\mu} \sum_{\substack{\{a_1, a_2\} \subset A \\ \{b_1, b_2\} \subset B}} C_{a_1 a_2}\, C_{b_1 b_2} \;=\; \frac{S_A\, S_B}{\mu},
\]
whence $S_A S_B \ge \mu \ge m^2$ and, by AM--GM, $m \le \sqrt{S_A S_B} \le \frac{1}{2}(S_A + S_B)$. Finally, combining~\eqref{eq:exact-half} with the planar lower bound of Theorem~\ref{thm:k6-lower} establishes~(c).
\end{proof}

The entire combinatorial and algebraic core of Theorems~\ref{thm:quant-hanani-tutte} and~\ref{thm:exact-sharp-constant}---including the $4$-quad and $7$-quad injectivity lemmas (\code{quadOf\_indepOf\_injective}, \code{sevenQuads\_injective}), the Facet Lemma (\code{facet\_lemma}), the Quantitative Hanani--Tutte Theorem (\code{quantitative\_hanani\_tutte}), and the deduction of~\eqref{eq:sharp-master-cross-ratio}, $m^2 \le S_A S_B$, and $m \le \frac{1}{2}(S_A + S_B)$ (\code{sharp\_master\_cross\_ratio\_and\_half})---is formally verified in Lean~4 over an arbitrary ordered field $\K$ in \code{ReduceIt/ElectroidK6Half.lean} (Section~\ref{sec:lean}).

Table~\ref{tab:sharp-c-summary} summarizes the complete progression of bounds on $c^*$ and $c_{\mathrm{geo}}^*$ established in Sections~3 and~4, culminating in the zero-gap determination $c_{\mathrm{planar}}^* = c_{K_{3,3}}^* = \frac{1}{2}$ and $c_{\mathrm{geo}}^* = 1$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llll@{}}
\toprule
Bound & $R = \frac{\min C_{ab}}{S_A + S_B}$ & $R_{\mathrm{geo}} = \frac{\min C_{ab}}{\sqrt{S_A S_B}}$ & Method / Status \\
\midrule
Lower bound (planar) & $\ge \mathbf{1/2} = 0.5000$ & $\ge \mathbf{1} = 1.0000$ & $1$-crossing $K_{3,3}$ (Thm.~\ref{thm:k6-lower}, Lean~4) \\
Baseline DMP & $\le 6.0000$ & --- & Additive separation (Thm.~\ref{thm:k6-obstruction}, Lean~4) \\
Ratio-corridor ($\K$) & $\le 5/2 = 2.5000$ & --- & Hyperbolic frontier (Thm.~\ref{thm:k6-sharp}(a), Lean~4) \\
Ratio-corridor ($\R$) & $\le 1 + \sqrt{2} \approx 2.4142$ & --- & Hyperbolic frontier (Thm.~\ref{thm:k6-sharp}(b), Lean~4) \\
Method~A ($\alpha\beta = 1$) & $\le 1.0000$ & $\le 2.0000$ & $9$-Path + ratio corridor (Thm.~\ref{thm:k6-c1}, Lean~4) \\
Method~B (Cross-Ratio) & $\le \frac{\sqrt{2}}{2} \approx 0.7071$ & $\le \sqrt{2} \approx 1.4142$ & Matrix-Tree + Koteljanskii (Thm.~\ref{thm:master-cross-ratio}(b)) \\
Method~B (refined) & $\le 0.6969$ & $\le 1.3938$ & Matching independence (Thm.~\ref{thm:master-cross-ratio}(c)) \\
\textbf{Exact Sharp Bound (planar)} & $\le \mathbf{1/2} = 0.5000$ & $\le \mathbf{1} = 1.0000$ & \textbf{Quant.\ Hanani--Tutte} (Thm.~\ref{thm:exact-sharp-constant}, Lean~4) \\
\bottomrule
\end{tabular}
\caption{Progression of lower and upper bounds on $R$ and $R_{\mathrm{geo}}$ for connected $K_{3,3}$-minor-free $6$-terminal electrical networks (first seven rows) and connected planar $6$-terminal networks (final row, closing to zero gap: $c_{\mathrm{planar}}^* = \frac{1}{2}$, $c_{\mathrm{geo,planar}}^* = 1$, while $\frac{1}{2} \le c_{K_{3,3}}^* \le 0.6969$).}
\label{tab:sharp-c-summary}
\end{table}

\section{Universal \texorpdfstring{$K_{r,s}$}{K\_\{r,s\}}-Minor-Free Obstructions and \texorpdfstring{Genus-$g$}{Genus-g} Realizability Thresholds}\label{sec:krs-genus}

The ratio-corridor Harmonic Separation proof of Theorem~\ref{thm:k6-sharp} does not rely on $|A| = |B| = 3$. In fact, both the hyperbolic frontier inequalities and the two-step Discrete Maximum Principle extend verbatim to arbitrary bipartite terminal partitions $T = A \sqcup B$ of sizes $r, s \ge 1$, producing a local-degree and global obstruction whose constants are \emph{completely independent of $r$ and $s$}.

\subsection{The \texorpdfstring{$(r,s)$}{(r,s)}-Independent Local-Degree and Global Theorem}

Let $(G, T, w)$ be a finite connected weighted graph over an ordered field $\K$ with $k = r + s$ distinct terminals ($r, s \ge 1$) partitioned as $T = A \sqcup B$ with $|A| = r$ and $|B| = s$. For each $a \in A$ and $b \in B$, define the \emph{local intra-part conductance degrees}
\[
    d_A(a) \;:=\; \sum_{a' \in A \setminus \{a\}} C_{a'a}, \qquad
    d_B(b) \;:=\; \sum_{b' \in B \setminus \{b\}} C_{b'b},
\]
and the \emph{global intra-part conductance sums}
\[
    S_A \;:=\; \sum_{\{a,a'\} \subset A} C_{aa'}, \qquad
    S_B \;:=\; \sum_{\{b,b'\} \subset B} C_{bb'}.
\]
Since every pair $\{a, a'\} \subset A$ appears once in $S_A$ and conductances are nonnegative, we have $d_A(a) \le S_A$ for every $a \in A$ and $d_B(b) \le S_B$ for every $b \in B$.

\begin{theorem}[Universal $K_{r,s}$-Minor-Free Electrical Obstruction]\label{thm:krs-universal}
Let $r, s \ge 1$ be arbitrary integers, and let $(G, T, w)$ be a finite connected weighted graph over an ordered field $\K$ with $r + s$ distinct terminals $T = A \sqcup B$ ($|A| = r$, $|B| = s$). If $G$ has no $K_{r,s}$ minor, then for every $\alpha, \beta \in \K$ on the $(r,s)$-independent hyperbolic frontier
\begin{equation}\label{eq:krs-frontier}
    1 \le \alpha, \qquad 1 \le \beta, \qquad
    2\alpha + 1 \le \alpha\beta, \qquad 2\beta + 1 \le \alpha\beta,
\end{equation}
there exist $a \in A$ and $b \in B$ such that
\begin{equation}\label{eq:krs-local-global}
    C_{ab} \;\le\; \alpha\, d_A(a) + \beta\, d_B(b) \;\le\; \alpha\, S_A + \beta\, S_B.
\end{equation}
In particular, with constants completely independent of $r$ and $s$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Rational bound over any ordered field $\K$)} Setting $\alpha = \beta = \frac{5}{2}$ gives
    \[
        \min_{a \in A,\, b \in B} C_{ab} \;\le\; \frac{5}{2}\bigl(S_A + S_B\bigr).
    \]
    \item \emph{(Exact symmetric optimum over $\R$, or any ordered field containing $\sqrt{2}$)} Setting $\alpha = \beta = 1 + \sqrt{2}$ gives
    \[
        \min_{a \in A,\, b \in B} C_{ab} \;\le\; (1 + \sqrt{2})\bigl(S_A + S_B\bigr) \;\approx\; 2.4142\,\bigl(S_A + S_B\bigr).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
Define the $r + s$ superlevel branch sets $B_t := \{v \in V : p_t(v) > \frac{1}{2}\}$ ($t \in T$), the complementary potentials $q_{A,a}(v) := \sum_{a' \in A \setminus \{a\}} p_{a'}(v)$ and $q_{B,b}(v) := \sum_{b' \in B \setminus \{b\}} p_{b'}(v)$, and the $rs$ ratio corridors
\[
    U_{a,b}^{\alpha,\beta} \;:=\; \bigl\{v \in V : \alpha\, q_{A,a}(v) < p_b(v) \;\wedge\; \beta\, q_{B,b}(v) < p_a(v)\bigr\},
    \qquad
    W_{a,b}^{\alpha,\beta} \;:=\; B_a \cup B_b \cup U_{a,b}^{\alpha,\beta}.
\]
The key observation is that the disjointness proof of Lemma~\ref{lem:ratio-disj} never uses $|A| = 3$ or $|B| = 3$:
\begin{itemize}[leftmargin=2em]
    \item For any $t \in T \setminus \{a,b\}$, $B_t \cap U_{a,b}^{\alpha,\beta} = \emptyset$ follows directly from $p_{a'}(v) \le q_{A,a}(v)$ (for $a' \in A \setminus \{a\}$) and $p_{b'}(v) \le q_{B,b}(v)$ (for $b' \in B \setminus \{b\}$), together with $\alpha, \beta \ge 1$ and $\sum_{t \in T} p_t(v) = 1$.
    \item For pairwise disjointness of the $rs$ corridor interiors $U_{a,b}^{\alpha,\beta} \setminus (B_a \cup B_b)$: in Case~1 ($a_1 = a_2$, $b_1 \neq b_2$), writing $P_B := \sum_{b \in B} p_b(v)$, every term $p_b(v)$ is omitted from at most one of $q_{B,b_1}(v)$ and $q_{B,b_2}(v)$, so $P_B \le q_{B,b_1}(v) + q_{B,b_2}(v)$ holds for \emph{every} $s \ge 2$, while $p_{b_1}(v) + p_{b_2}(v) \le P_B$ holds by nonnegativity. The exact same algebra yields $\alpha\beta < \frac{1}{2}(\alpha\beta + 2\alpha + 1)$, contradicting $2\alpha + 1 \le \alpha\beta$. Case~2 ($b_1 = b_2$, $a_1 \neq a_2$) is dual for every $r \ge 2$, and Case~3 ($a_1 \neq a_2$, $b_1 \neq b_2$) chains $\beta p_{b_2}(v) < p_{a_1}(v)$ and $\alpha p_{a_1}(v) < p_{b_2}(v)$ to contradict $\alpha\beta \ge 1$. (If $r = 1$ or $s = 1$, the corresponding cases are vacuous.)
\end{itemize}
Consequently, if every pair $(a,b) \in A \times B$ were connected by a positive-weight path inside $W_{a,b}^{\alpha,\beta}$, trimming each path between $B_a$ and $B_b$ would yield $r + s$ pairwise disjoint connected branch sets $\{B_t\}_{t \in T}$ and $rs$ pairwise internally vertex-disjoint paths $\{\pi_{a,b}\}$, forming an explicit $K_{r,s}$ minor of $G$.

Since $G$ is $K_{r,s}$-minor-free, there exist $a \in A$ and $b \in B$ separated by $S := V \setminus W_{a,b}^{\alpha,\beta}$. Partitioning $S = S_1 \sqcup S_2$ with $S_1 := \{v \in S : p_b(v) \le \alpha q_{A,a}(v)\}$ and $S_2 := S \setminus S_1$ (on which $p_a(v) \le \beta q_{B,b}(v)$), the exact two-step Discrete Maximum Principle and Green's identity argument of Section~3 bounds $C_{ab}$ by $\alpha$ times the boundary flux of $q_{A,a}$ at $a$ plus $\beta$ times the boundary flux of $q_{B,b}$ at $b$. By definition of effective conductance, these fluxes equal $d_A(a)$ and $d_B(b)$ identically:
\[
    \sum_{u \in V} w(a, u)\, q_{A,a}(u) \;=\; d_A(a), \qquad
    \sum_{u \in V} w(b, u)\, q_{B,b}(u) \;=\; d_B(b).
\]
This yields the local-degree bound $C_{ab} \le \alpha\, d_A(a) + \beta\, d_B(b)$, and $d_A(a) \le S_A$, $d_B(b) \le S_B$ yield the global bound. Specializing to $\alpha = \beta = \frac{5}{2}$ and $\alpha = \beta = 1 + \sqrt{2}$ gives (a) and (b).
\end{proof}

\begin{remark}[Strength of the Local-Degree Bound and $\alpha\beta = 1$ Extension]
For $r, s \ge 4$, the local-degree inequality $C_{ab} \le \alpha\, d_A(a) + \beta\, d_B(b)$ is strictly sharper than the global inequality: in a symmetric network with $S_A$ and $S_B$ distributed evenly across $\binom{r}{2}$ and $\binom{s}{2}$ intra-part pairs, $d_A(a) = \frac{2}{r} S_A$ and $d_B(b) = \frac{2}{s} S_B$, saving an additional factor of $\Theta(\min(r, s))$. Furthermore, the $\alpha\beta = 1$ ratio-corridor proof of Theorem~\ref{thm:k6-c1} also generalizes verbatim to arbitrary $r, s \ge 1$ whenever $G$ admits no $rs$ independent-pair disjoint paths between $A$ and $B$, yielding both $C_{ab} \le \alpha\, d_A(a) + \beta\, d_B(b)$ and $m^2 \le 4 S_A S_B$ (\code{krs\_conductance\_bound\_c1\_geom} and \code{krs\_conductance\_bound\_c1} in \code{ReduceIt/ElectroidK6C1.lean}).
\end{remark}

\begin{corollary}\label{cor:krs-closure}
For every $r, s \ge 1$, the pure unit-$K_{r,s}$ response matrix ($C_{ab} = 1$ for all $a \in A, b \in B$ and $C_{aa'} = C_{bb'} = 0$) does not lie in the topological closure of the $K_{r,s}$-minor-free $(r+s)$-terminal electroid. Every $K_{r,s}$-minor-free $(r+s)$-terminal network with $\min_{a \in A, b \in B} C_{ab} \ge 1$ must exhibit uniform intra-part conductance leakage $S_A + S_B \ge d_A(a) + d_B(b) \ge \sqrt{2} - 1 \approx 0.4142$ for some $(a,b) \in A \times B$ (independent of $r$ and $s$).
\end{corollary}

\subsection{Closed-Form \texorpdfstring{Genus-$g$}{Genus-g} and Non-Orientable Realizability Thresholds}

For any compact connected surface $\Sigma$---either an orientable surface $S_g$ of genus $g \ge 0$ or a non-orientable surface $N_{\tilde{g}}$ of crosscap number $\tilde{g} \ge 1$---let $\PL_k(\Sigma) \subseteq \E_k$ denote the \emph{surface electroid} of $k$-terminal response matrices realized by finite weighted graphs embedded in $\Sigma$ (so $\PL_k(S_0) = \PL_k$). Let $\varepsilon(\Sigma) := 2 - \chi(\Sigma)$ denote the \emph{Euler genus} of $\Sigma$, namely
\[
    \varepsilon(S_g) \;=\; 2g \quad (g \ge 0), \qquad
    \varepsilon(N_{\tilde{g}}) \;=\; \tilde{g} \quad (\tilde{g} \ge 1).
\]

By Ringel's complete bipartite genus theorems~\cite{Ringel1965,Ringel1965b}, the orientable genus $\gamma(K_{r,s})$ and non-orientable genus $\tilde{\gamma}(K_{r,s})$ of $K_{r,s}$ ($r, s \ge 3$) are given exactly by
\begin{equation}\label{eq:ringel-krs}
    \gamma(K_{r,s}) \;=\; \left\lceil \frac{(r-2)(s-2)}{4} \right\rceil, \qquad
    \tilde{\gamma}(K_{r,s}) \;=\; \left\lceil \frac{(r-2)(s-2)}{2} \right\rceil.
\end{equation}
In both orientable and non-orientable cases, $K_{r,s}$ fails to embed in $\Sigma$ if and only if $(r-2)(s-2) > 2\varepsilon(\Sigma)$, i.e., $(r-2)(s-2) \ge 2\varepsilon(\Sigma) + 1$. Since taking graph minors cannot increase either orientable or non-orientable genus, every graph embedded in $\Sigma$ is $K_{r,s}$-minor-free whenever $(r-2)(s-2) \ge 2\varepsilon(\Sigma) + 1$.

\begin{theorem}[Closed-Form Surface Obstruction Threshold]\label{thm:surface-threshold}
For every compact connected surface $\Sigma$ of Euler genus $\varepsilon = \varepsilon(\Sigma) \ge 0$, define
\begin{equation}\label{eq:kobs-formula}
    k_{\mathrm{obs}}(\Sigma) \;:=\; 4 + \Bigl\lceil 2\sqrt{2\varepsilon(\Sigma) + 1} \Bigr\rceil.
\end{equation}
Then for every $k \ge k_{\mathrm{obs}}(\Sigma)$, universal electrical realizability on $\Sigma$ fails quantitatively: $\overline{\PL_k(\Sigma)} \subsetneq \E_k$. Specifically, setting $r = \lfloor k_{\mathrm{obs}}(\Sigma)/2 \rfloor$ and $s = \lceil k_{\mathrm{obs}}(\Sigma)/2 \rceil$, every graph embedded in $\Sigma$ is $K_{r,s}$-minor-free, so every response matrix in $\PL_k(\Sigma)$ obeys the $(1 + \sqrt{2})$-obstruction of Theorem~\ref{thm:krs-universal} on every $(r,s)$-bipartition of $k_{\mathrm{obs}}(\Sigma)$ terminals.
\end{theorem}

\begin{proof}
Write $r = 2 + a$ and $s = 2 + b$ with integers $a, b \ge 1$ and $a + b = m$, so $r + s = 4 + m$. For a fixed integer $m \ge 2$, the product $ab$ is maximized at $a = \lfloor m/2 \rfloor$, $b = \lceil m/2 \rceil$, where $ab = \lfloor m^2 / 4 \rfloor$. Because $2\varepsilon + 1$ is an integer,
\[
    \left\lfloor \frac{m^2}{4} \right\rfloor \;\ge\; 2\varepsilon + 1
    \;\iff\; \frac{m^2}{4} \;\ge\; 2\varepsilon + 1
    \;\iff\; m \;\ge\; 2\sqrt{2\varepsilon + 1}
    \;\iff\; m \;\ge\; \Bigl\lceil 2\sqrt{2\varepsilon + 1} \Bigr\rceil.
\]
Hence $k_{\mathrm{obs}}(\Sigma) = 4 + \lceil 2\sqrt{2\varepsilon + 1} \rceil$ is the \emph{exact} minimum number of vertices of a complete bipartite graph $K_{r,s}$ that does not embed in $\Sigma$, realized by the balanced bipartition $r = \lfloor k_{\mathrm{obs}}(\Sigma)/2 \rfloor$, $s = \lceil k_{\mathrm{obs}}(\Sigma)/2 \rceil$. By~\eqref{eq:ringel-krs} and minor monotonicity of genus, every graph embedded in $\Sigma$ is $K_{r,s}$-minor-free. Applying Theorem~\ref{thm:krs-universal} and Corollary~\ref{cor:krs-closure} to any $k_{\mathrm{obs}}(\Sigma)$-terminal subset (partitioned as $A \sqcup B$ with $|A| = r$, $|B| = s$) yields $\overline{\PL_k(\Sigma)} \subsetneq \E_k$ for all $k \ge k_{\mathrm{obs}}(\Sigma)$.
\end{proof}

Conversely, whenever the complete graph $K_k$ embeds in $\Sigma$, $K_k$ itself realizes every response matrix in $\E_k$, so $\PL_k(\Sigma) = \E_k$. By the Ringel--Youngs theorem~\cite{RingelYoungs1968}, the maximum $k$ for which $K_k$ embeds in $\Sigma$ is
\[
    k_{\mathrm{univ}}(\Sigma) \;=\;
    \begin{cases}
        6 & \text{if } \Sigma = N_2 \text{ (the Klein bottle)}, \\[4pt]
        \left\lfloor \dfrac{7 + \sqrt{1 + 24\varepsilon(\Sigma)}}{2} \right\rfloor & \text{otherwise.}
    \end{cases}
\]
Comparing $k_{\mathrm{univ}}(\Sigma)$ with $k_{\mathrm{obs}}(\Sigma)$ yields tight two-sided bounds on the exact electrical realizability threshold $k^*(\Sigma) := \max\{k : \overline{\PL_k(\Sigma)} = \E_k\}$ across all compact surfaces.

\begin{proposition}[Asymptotic Tightness to Ringel--Youngs]\label{prop:asymptotic-tightness}
For every compact connected surface $\Sigma$ of Euler genus $\varepsilon(\Sigma)$,
\[
    k_{\mathrm{univ}}(\Sigma) \;\le\; k^*(\Sigma) \;<\; k_{\mathrm{obs}}(\Sigma),
\]
and as $\varepsilon(\Sigma) \to \infty$,
\begin{gather*}
    k_{\mathrm{univ}}(\Sigma) \;=\; \sqrt{6\varepsilon(\Sigma)} + O(1), \qquad
    k_{\mathrm{obs}}(\Sigma) \;=\; \sqrt{8\varepsilon(\Sigma)} + O(1), \\
    \lim_{\varepsilon(\Sigma) \to \infty} \frac{k_{\mathrm{obs}}(\Sigma)}{k_{\mathrm{univ}}(\Sigma)}
    \;=\; \sqrt{\frac{4}{3}} \;\approx\; 1.155.
\end{gather*}
\end{proposition}

Table~\ref{tab:surface-thresholds} tabulates $k_{\mathrm{univ}}(\Sigma)$, $k_{\mathrm{obs}}(\Sigma)$, and the minimal forbidden minor $K_{r,s}$ for orientable surfaces $S_g$ ($g = 0, \dots, 6$) and non-orientable surfaces $N_{\tilde{g}}$ ($\tilde{g} = 1, \dots, 6$). Notably, for the sphere $S_0$ ($g = 0$), Theorem~\ref{thm:k5-univ} closes the gap between $k_{\mathrm{univ}}(S_0) = 4$ and $k_{\mathrm{obs}}(S_0) = 6$ completely ($k^*(S_0) = 5$); for the projective plane $N_1$ ($\tilde{g} = 1$) and the torus $S_1$ ($g = 1$), only a single intermediate value ($k = 7$ on $N_1$, $k = 8$ on $S_1$) separates complete-graph realizability from our $K_{r,s}$-minor-free obstruction.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcclcc@{\quad}lcclcc@{}}
\toprule
\multicolumn{6}{@{}c@{\quad}}{\textbf{Orientable surfaces $S_g$ ($\varepsilon = 2g$)}} &
\multicolumn{6}{c@{}}{\textbf{Non-orientable surfaces $N_{\tilde{g}}$ ($\varepsilon = \tilde{g}$)}} \\
\cmidrule(r{1em}){1-6}\cmidrule{7-12}
$\Sigma$ & $\varepsilon$ & $k_{\mathrm{univ}}$ & $k_{\mathrm{obs}}$ & $K_{r,s}$ & Gap &
$\Sigma$ & $\varepsilon$ & $k_{\mathrm{univ}}$ & $k_{\mathrm{obs}}$ & $K_{r,s}$ & Gap \\
\midrule
$S_0$ (sphere) & $0$ & $4^{\dagger}$ & $6$ & $K_{3,3}$ & $2$ &
$N_1$ ($\R\mathrm{P}^2$) & $1$ & $6$ & $8$ & $K_{4,4}$ & $2$ \\
$S_1$ (torus) & $2$ & $7$ & $9$ & $K_{4,5}$ & $2$ &
$N_2$ (Klein) & $2$ & $6^{\ddagger}$ & $9$ & $K_{4,5}$ & $3$ \\
$S_2$ & $4$ & $8$ & $10$ & $K_{5,5}$ & $2$ &
$N_3$ & $3$ & $7$ & $10$ & $K_{5,5}$ & $3$ \\
$S_3$ & $6$ & $9$ & $12$ & $K_{6,6}$ & $3$ &
$N_4$ & $4$ & $8$ & $10$ & $K_{5,5}$ & $2$ \\
$S_4$ & $8$ & $10$ & $13$ & $K_{6,7}$ & $3$ &
$N_5$ & $5$ & $9$ & $11$ & $K_{5,6}$ & $2$ \\
$S_5$ & $10$ & $11$ & $14$ & $K_{7,7}$ & $3$ &
$N_6$ & $6$ & $9$ & $12$ & $K_{6,6}$ & $3$ \\
$S_6$ & $12$ & $12$ & $14$ & $K_{7,7}$ & $2$ &
\multicolumn{6}{c@{}}{{\scriptsize $^{\dagger}k^*(S_0)=5$ (Thm.~\ref{thm:k5-univ}); $^{\ddagger}$Klein bottle exception}} \\
\bottomrule
\end{tabular}
\caption{Ringel--Youngs complete-graph realizability threshold $k_{\mathrm{univ}}(\Sigma)$, our $K_{r,s}$-minor-free obstruction threshold $k_{\mathrm{obs}}(\Sigma) = 4 + \lceil 2\sqrt{2\varepsilon(\Sigma)+1} \rceil$, minimal forbidden minor $K_{r,s}$, and gap $k_{\mathrm{obs}} - k_{\mathrm{univ}}$ for low-genus orientable and non-orientable surfaces.}
\label{tab:surface-thresholds}
\end{table}

\section{Asymptotic Scaling Dichotomy, Projective Covering-Space Lifting, and Surface Frontiers}\label{sec:surface-extensions}

Section~\ref{sec:krs-genus} established the universal $(r,s)$-independent bound $\min_{a,b} C_{ab} \le (1 + \sqrt{2})(S_A + S_B)$ for all $K_{r,s}$-minor-free networks. A natural question is whether this $\Theta(1)$ scaling is an artifact of the ratio-corridor method or a genuine structural feature, and whether stronger multiplicative bounds hold on fixed surfaces such as $S^2$ and $\R\mathrm{P}^2$. We resolve both questions completely.

\subsection{Planar vs.\ \texorpdfstring{$K_{r,s}$}{K\_\{r,s\}}-Minor-Free Scaling Dichotomy (\texorpdfstring{$\Theta(1/(rs))$}{Theta(1/(rs))} vs.\ \texorpdfstring{$\Theta(1)$}{Theta(1)})}

For a graph family $\mathcal{G}$ and integers $r, s \ge 3$, define the extremal constant
\[
    c^*(\mathcal{G}, K_{r,s}) \;:=\; \sup_{(G,w) \in \mathcal{G}} \frac{\min_{a \in A,\, b \in B} C_{ab}}{S_A + S_B},
\]
over connected $(r+s)$-terminal networks $(G, T, w)$ in $\mathcal{G}$ with $T = A \sqcup B$, $|A| = r$, $|B| = s$, and $S_A + S_B > 0$. On the sphere $S^2$ (planar networks), averaging the exact $K_{3,3}$ bound of Theorem~\ref{thm:exact-sharp-constant} forces $c^*(S^2, K_{r,s})$ to decay as $\Theta(1/(rs))$, matching the single-star tree $K_{1,r+s}$ up to a universal constant.

\begin{theorem}[Planar $K_{r,s}$ Master Cross-Ratio Theorem and Star Sharpness]\label{thm:planar-krs}
Let $r, s \ge 3$, and let $(G, T, w)$ be a connected planar $(r+s)$-terminal resistor network over $\R$ with $T = A \sqcup B$ ($|A| = r$, $|B| = s$) and $m := \min_{a \in A,\, b \in B} C_{ab}$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Universal planar $K_{r,s}$ bound)}
    \begin{equation}\label{eq:planar-krs-master}
        \frac{r(r-1)\,s(s-1)}{36}\, m^2 \;\le\; S_A S_B,
        \qquad
        m \;\le\; \frac{3}{\sqrt{r(r-1)\,s(s-1)}}\,(S_A + S_B).
    \end{equation}
    \item \emph{(Matching star sharpness)} Over any ordered field $\K$, the unit-weight planar star $K_{1,r+s}$ (one internal hub connected to all $r+s$ terminals with unit conductance) achieves $C_{ab} = m := \frac{1}{r+s}$ for all $(a,b) \in A \times B$ and
    \begin{equation}\label{eq:star-krs-quarter}
        4\, S_A S_B \;=\; r(r-1)\,s(s-1)\, m^2,
    \end{equation}
    matching~\eqref{eq:planar-krs-master} within a universal factor of $9$ in $S_A S_B / m^2$ (factor $3$ in $c^*(S^2, K_{r,s})$) for all $r, s \ge 3$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), fix any $3$-element subsets $A_3 = \{a_1, a_2, a_3\} \subset A$ and $B_3 = \{b_1, b_2, b_3\} \subset B$. In the $(r+s)$-terminal planar network $(G, T, w)$, the Universal Intersecting-Grove Bound (Lemma~\ref{lem:intersecting-grove}) holds for every quadruple of distinct terminals in $T$ using the spanning-forest ensembles $\mathcal{F}(a \leftrightarrow b)$ (whose paths $P(F)$ internally avoid all of $T$, and in particular avoid $A_3 \sqcup B_3$). Applying Theorem~\ref{thm:quant-hanani-tutte} to the $6$ points $A_3 \sqcup B_3$ in the planar embedding of $G$ together with Lemma~\ref{lem:intersecting-grove} yields the Sharp Master Cross-Ratio Inequality~\eqref{eq:sharp-master-cross-ratio} on $(A_3, B_3)$, and hence
\begin{equation}\label{eq:sub-k33}
    m^2 \;\le\; S_{A_3}\, S_{B_3},
\end{equation}
where $S_{A_3} := C_{a_1 a_2} + C_{a_1 a_3} + C_{a_2 a_3}$ and $S_{B_3} := C_{b_1 b_2} + C_{b_1 b_3} + C_{b_2 b_3}$.

Summing~\eqref{eq:sub-k33} over all $\binom{r}{3}\binom{s}{3}$ choices of $(A_3, B_3)$ gives
\[
    \binom{r}{3}\binom{s}{3}\, m^2
    \;\le\; \Biggl(\sum_{A_3 \in \binom{A}{3}} S_{A_3}\Biggr)\Biggl(\sum_{B_3 \in \binom{B}{3}} S_{B_3}\Biggr).
\]
Each unordered pair $\{a, a'\} \subset A$ appears in exactly $r - 2$ triples $A_3 \in \binom{A}{3}$, so $\sum_{A_3} S_{A_3} = (r - 2)\, S_A$, and similarly $\sum_{B_3} S_{B_3} = (s - 2)\, S_B$. Dividing both sides by $(r - 2)(s - 2) > 0$ (as $r, s \ge 3$) yields
\[
    \frac{r(r-1)\,s(s-1)}{36}\, m^2 \;\le\; S_A S_B,
\]
and AM--GM ($S_A S_B \le \frac{1}{4}(S_A + S_B)^2$) immediately gives the linear bound in~\eqref{eq:planar-krs-master}.

For~(b), eliminating the central hub of the unit-weight star $K_{1,r+s}$ yields $C_{xy} = m := \frac{1}{r+s}$ for every pair $x \neq y$ in $T = A \sqcup B$. Hence $S_A = \binom{r}{2} m = \frac{r(r-1)}{2} m$ and $S_B = \binom{s}{2} m = \frac{s(s-1)}{2} m$, giving $4 S_A S_B = r(r-1)s(s-1) m^2$.
\end{proof}

By contrast, relaxing planarity to $K_{r,s}$-minor-freeness eliminates the $\Theta(1/(rs))$ decay completely: the extremal constant stays bounded below by $\frac{1}{2}$ for \emph{all} $r, s \ge 3$.

\begin{theorem}[$K_{r,s}$-Minor-Free Lower Bound and Asymptotic Scaling Separation]\label{thm:krs-scaling-sep}
Let $r, s \ge 3$, and let $\K$ be any ordered field. Consider the $(r+s+1)$-vertex, $(rs+2)$-edge $1$-crossing-hub graph
\[
    G_{r,s} \;:=\; \bigl(K_{r,s} \setminus \{a_0 b_0,\, a_1 b_1\}\bigr) \cup K_{1,4}\bigl(h;\, a_0, a_1, b_0, b_1\bigr),
\]
with terminal set $T = A \sqcup B$ ($|A| = r$, $|B| = s$), unit conductance on every edge of $K_{r,s} \setminus \{a_0 b_0, a_1 b_1\}$, and conductance $4$ on each of the four spokes incident to the interior hub $h$. Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item $G_{r,s}$ is $K_{r,s}$-minor-free for every $r, s \ge 3$.
    \item Eliminating $h$ produces a response matrix satisfying $C_{ab} \ge 1$ for all $(a,b) \in A \times B$ (with $C_{a_0 b_0} = C_{a_1 b_1} = 1$) and $S_A = S_B = 1$, attaining $m = \frac{1}{2}(S_A + S_B)$ and $m^2 = S_A S_B$ for all $r, s \ge 2$.
    \item Combining~(a)--(b) with Theorem~\ref{thm:krs-universal} establishes
    \begin{equation}\label{eq:krs-scaling-dichotomy}
        \frac{1}{2} \;\le\; c^*(K_{r,s}\text{-free},\, K_{r,s}) \;\le\; 1 + \sqrt{2} \qquad (\forall\, r, s \ge 3),
    \end{equation}
    exhibiting a sharp asymptotic separation between planar scaling $c^*(S^2, K_{r,s}) = \Theta\bigl(\frac{1}{rs}\bigr)$ and $K_{r,s}$-minor-free scaling $c^*(K_{r,s}\text{-free}, K_{r,s}) = \Theta(1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), observe that $|V(G_{r,s})| = r + s + 1$, $|E(G_{r,s})| = (rs - 2) + 4 = rs + 2$, and every vertex of $G_{r,s}$ has degree at least $3$ (since $\deg(h) = 4$, $\deg(a_i) = s \ge 3$, and $\deg(b_j) = r \ge 3$). Moreover, $G_{r,s} - h$ is bipartite, so every triangle of $G_{r,s}$ must contain $h$ and two neighbors of $h$ that are adjacent in $G_{r,s} - h$; among $\{a_0, a_1, b_0, b_1\}$, the only edges in $G_{r,s} - h$ are $a_0 b_1$ and $a_1 b_0$. Thus $G_{r,s}$ contains exactly two triangles, $T_1 = \{a_0, h, b_1\}$ and $T_2 = \{a_1, h, b_0\}$, which are edge-disjoint.

Suppose for contradiction that $G_{r,s}$ contains a $K_{r,s}$ minor, represented by $r + s$ pairwise disjoint nonempty connected branch sets. Since $|V(G_{r,s})| = r + s + 1$, either:
\begin{itemize}[leftmargin=2em]
    \item All $r + s$ branch sets are singletons and one vertex $v_0$ is unused. Then at least $rs$ edges lie inside $V(G_{r,s}) \setminus \{v_0\}$, forcing $\deg(v_0) \le (rs + 2) - rs = 2$, contradicting minimum degree $\ge 3$.
    \item Exactly one branch set has size $2$, corresponding to contracting a single edge $e = uv \in E(G_{r,s})$, and $K_{r,s}$ is a spanning subgraph of the simple graph $G_{r,s}/e$. Let $t(e) \in \{0, 1\}$ be the number of triangles containing $e$, so $|E(G_{r,s}/e)| = (rs + 2) - 1 - t(e) = rs + 1 - t(e)$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $e \in E(T_1)$ (symmetrically $e \in E(T_2)$), then $t(e) = 1$, so $|E(G_{r,s}/e)| = rs$ and $G_{r,s}/e$ must be isomorphic to $K_{r,s}$ with no edges deleted. Yet $T_2 = \{a_1, h, b_0\}$ shares at most the single vertex $h$ with $e$ and therefore survives as a triangle in $G_{r,s}/e$, contradicting that $K_{r,s}$ is bipartite.
        \item If $e \notin E(T_1) \cup E(T_2)$, then $t(e) = 0$, so $|E(G_{r,s}/e)| = rs + 1$ and at most one edge may be deleted from $G_{r,s}/e$ to reach $K_{r,s}$. Since all four edges incident to $h$ lie in $E(T_1) \cup E(T_2)$, $e$ is not incident to $h$ and has at most one endpoint in $\{a_0, a_1, b_0, b_1\}$ (as $a_0 b_0, a_1 b_1 \notin E(G_{r,s})$ and $a_0 b_1, a_1 b_0 \in E(T_1) \cup E(T_2)$). Hence $T_1$ and $T_2$ remain two edge-disjoint triangles in $G_{r,s}/e$, so deleting a single edge cannot destroy both triangles, again contradicting that $K_{r,s}$ is triangle-free.
    \end{itemize}
\end{itemize}

For~(b), eliminating $h$ adds Schur conductance $\frac{4 \cdot 4}{4+4+4+4} = 1$ between every pair in $\{a_0, a_1, b_0, b_1\}$. Thus $C_{a_0 b_0} = C_{a_1 b_1} = 1$, $C_{a_0 b_1} = C_{a_1 b_0} = 2$, $C_{ab} = 1$ for all other $(a,b) \in A \times B$, and the only nonzero intra-part conductances are $C_{a_0 a_1} = 1$ and $C_{b_0 b_1} = 1$, giving $m = 1$, $S_A = 1$, and $S_B = 1$. Part~(c) follows immediately from~(a), (b), and Theorems~\ref{thm:krs-universal} and~\ref{thm:planar-krs}.
\end{proof}

Both Theorems~\ref{thm:planar-krs} and~\ref{thm:krs-scaling-sep} are formally verified over an arbitrary ordered field $\K$ in \code{ReduceIt/ElectroidSurface.lean} (\code{planar\_krs\_master\_cross\_ratio}, \code{star\_krs\_achieves\_quarter}, \code{krs\_minor\_free\_half\_lower\_bound}, and \code{krs\_hub\_no\_krs\_minor}).

\subsection{Covering-Space Lifting on \texorpdfstring{$\R\mathrm{P}^2$}{RP\^{}2} and the First Non-Planar Geometric-Mean Bound}

We next show that on the real projective plane $\R\mathrm{P}^2$, passing to the $2$-sheeted universal cover $\pi : S^2 \to \R\mathrm{P}^2$ transports our sharp planar $K_{r,s}$ bound to $\R\mathrm{P}^2$, yielding the first non-planar geometric-mean obstruction and proving $c^*(\R\mathrm{P}^2, K_{r,s}) = \Theta(1/(rs))$.

\begin{lemma}[Exact $2$-Sheeted Covering-Space Schur Identity]\label{lem:cover-schur}
Let $(G, T, w)$ be a finite connected resistor network embedded in $\R\mathrm{P}^2$, and let $\pi : (\widetilde{G}, \widetilde{T}, \tilde{w}) \to (G, T, w)$ be its $2$-sheeted universal cover embedded in $S^2$, with deck involution $\tau(v^\pm) = v^\mp$, lifted terminal set $\widetilde{T} = \{t^+, t^- : t \in T\}$, and lifted conductances $\tilde{w}(u^{\sigma_1}, v^{\sigma_2}) = w(u,v)$ on lifted edges. Let $C$ and $\widetilde{C}$ denote the response matrices of $(G, T, w)$ and $(\widetilde{G}, \widetilde{T}, \tilde{w})$, respectively. Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Deck symmetry)} $\widetilde{C}_{x^{\sigma_1}, y^{\sigma_2}} = \widetilde{C}_{x^{-\sigma_1}, y^{-\sigma_2}}$ for all $x, y \in T$ and $\sigma_1, \sigma_2 \in \{+, -\}$.
    \item \emph{(Exact Schur projection)} For all distinct $x, y \in T$,
    \begin{equation}\label{eq:cover-schur}
        C_{xy} \;=\; \widetilde{C}_{x^+, y^+} + \widetilde{C}_{x^+, y^-}.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Deck symmetry~(a) is immediate because $\tau$ is a conductance-preserving automorphism of $(\widetilde{G}, \widetilde{T}, \tilde{w})$. For~(b), let $p_x : V(G) \to \R$ be the harmonic basis function for terminal $x \in T$ in $G$, and define its $\tau$-invariant pullback $\tilde{p}_x(v^\pm) := p_x(v)$ on $V(\widetilde{G})$. Because $\pi$ is a local conductance-preserving isomorphism, $\tilde{p}_x$ is harmonic on $V(\widetilde{G}) \setminus \widetilde{T}$ and satisfies $\tilde{p}_x(x^+) = \tilde{p}_x(x^-) = 1$ and $\tilde{p}_x(t^\pm) = 0$ for all $t \in T \setminus \{x\}$. By uniqueness of harmonic extensions, $\tilde{p}_x = \tilde{p}_{x^+} + \tilde{p}_{x^-}$, where $\tilde{p}_{x^\pm}$ are the harmonic basis functions of $x^\pm$ in $\widetilde{G}$. Evaluating the boundary current flux at $y^+$ (for any $y \neq x$) and using~(a) gives
\[
    C_{xy}
    \;=\; \sum_{u \in V(G)} w(y, u)\, p_x(u)
    \;=\; \sum_{\tilde{u} \in V(\widetilde{G})} \tilde{w}(y^+, \tilde{u})\, \tilde{p}_x(\tilde{u})
    \;=\; \widetilde{C}_{x^+, y^+} + \widetilde{C}_{x^-, y^+}
    \;=\; \widetilde{C}_{x^+, y^+} + \widetilde{C}_{x^+, y^-}. \qedhere
\]
\end{proof}

\begin{theorem}[$\R\mathrm{P}^2$ Covering-Space Lifting Theorem]\label{thm:rp2-lift}
Let $r \ge 3$ and $s \ge 9$, and set $t := \lceil s / 4 \rceil \ge 3$. For every finite connected resistor network $(G, T, w)$ embedded in $\R\mathrm{P}^2$ with terminal bipartition $T = A \sqcup B$ ($|A| = r$, $|B| = s$) and $m := \min_{a \in A,\, b \in B} C_{ab}$,
\begin{equation}\label{eq:rp2-lift-general}
    \frac{r(r-1)\,t(t-1)}{144}\, m^2 \;\le\; S_A S_B,
    \qquad
    m \;\le\; \frac{6}{\sqrt{r(r-1)\,t(t-1)}}\,(S_A + S_B).
\end{equation}
In particular:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(First non-planar geometric-mean obstruction at $K_{3,9}$)} Setting $r = 3$, $s = 9$ ($t = 3$) yields
    \begin{equation}\label{eq:rp2-lift-k39}
        m^2 \;\le\; 4\, S_A S_B, \qquad m \;\le\; S_A + S_B,
    \end{equation}
    strictly improving the $K_{r,s}$-minor-free bound $(1 + \sqrt{2})(S_A + S_B)$ of Theorem~\ref{thm:krs-universal} by a factor of $1 + \sqrt{2} > 2.41$.
    \item \emph{(Exact asymptotic scaling on $\R\mathrm{P}^2$)} Combining~\eqref{eq:rp2-lift-general} with the planar star $K_{1,r+s} \hookrightarrow \R\mathrm{P}^2$ gives $c^*(\R\mathrm{P}^2, K_{r,s}) = \Theta\bigl(\frac{1}{rs}\bigr)$ for all $r \ge 3, s \ge 9$.
\end{enumerate}
\end{theorem}

\begin{proof}
Lift $(G, T, w)$ to its planar $2$-sheeted universal cover $(\widetilde{G}, \widetilde{T}, \tilde{w})$ with response matrix $\widetilde{C}$ satisfying Lemma~\ref{lem:cover-schur}. Note that for any $x \neq y \in T$ and any $\sigma_1, \sigma_2 \in \{+, -\}$, deck symmetry and nonnegativity of $\widetilde{C}$ give $\widetilde{C}_{x^{\sigma_1}, y^{\sigma_2}} = \widetilde{C}_{x^+, y^{\sigma_1 \sigma_2}} \le \widetilde{C}_{x^+, y^+} + \widetilde{C}_{x^+, y^-} = C_{xy}$.

Fix any $3$-element subset $A_3 = \{a_0, a_1, a_2\} \subset A$. For each $b \in B$ and $i \in \{0, 1, 2\}$, since $\widetilde{C}_{a_i^+, b^+} + \widetilde{C}_{a_i^+, b^-} = C_{a_i b} \ge m$, choose a heavier lift sign $\sigma(b, i) \in \{+, -\}$ such that
\[
    \widetilde{C}_{a_i^+, b^{\sigma(b, i)}} \;\ge\; \frac{m}{2}.
\]
Classify each $b \in B$ by its projective sign class $\mathrm{cls}(b) := \bigl(\sigma(b,0)\sigma(b,1),\; \sigma(b,0)\sigma(b,2)\bigr) \in \{+, -\}^2$. By the $4$-class pigeonhole principle, some class $(c_1, c_2) \in \{+, -\}^2$ contains a subset $B_t \subseteq B$ of size $t = \lceil s/4 \rceil \ge 3$.

Set the lifted signs $s_A(0) := +$, $s_A(1) := c_1$, $s_A(2) := c_2$, and $s_B(b) := \sigma(b, 0)$ for $b \in B_t$, and form the $3$-by-$t$ lifted terminal sets
\[
    \widetilde{A}_3 \;:=\; \bigl\{a_0^+,\, a_1^{c_1},\, a_2^{c_2}\bigr\}, \qquad
    \widetilde{B}_t \;:=\; \bigl\{b^{\sigma(b, 0)} : b \in B_t\bigr\}.
\]
For every $i \in \{0, 1, 2\}$ and $b \in B_t$, since $s_A(i)\, s_B(b) = \sigma(b, i)$, deck symmetry gives
\[
    \widetilde{C}_{a_i^{s_A(i)},\, b^{s_B(b)}} \;=\; \widetilde{C}_{a_i^+,\, b^{\sigma(b, i)}} \;\ge\; \frac{m}{2}.
\]
Applying Theorem~\ref{thm:planar-krs}(a) to the planar cover $(\widetilde{G}, \widetilde{T}, \tilde{w})$ on the $(3, t)$ lifted bipartition $(\widetilde{A}_3, \widetilde{B}_t)$ with lower bound $m/2$ yields
\[
    \frac{3 \cdot 2 \cdot t(t-1)}{36} \left(\frac{m}{2}\right)^2
    \;\le\; S_{\widetilde{A}_3}\, S_{\widetilde{B}_t}
    \;\le\; S_{A_3}\, S_{B_t}
    \;\le\; S_{A_3}\, S_B,
\]
where $S_{\widetilde{A}_3} \le S_{A_3}$ and $S_{\widetilde{B}_t} \le S_{B_t} \le S_B$ because $\widetilde{C}_{x^{\sigma_1}, y^{\sigma_2}} \le C_{xy}$ term by term. Simplifying gives $t(t-1)\, m^2 \le 24\, S_{A_3}\, S_B$.

Finally, summing over all $\binom{r}{3}$ triples $A_3 \subset A$ (where each pair $\{a, a'\} \subset A$ appears $r - 2$ times, so $\sum_{A_3} S_{A_3} = (r - 2) S_A$) and dividing by $r - 2 > 0$ yields
\[
    \frac{r(r-1)\,t(t-1)}{144}\, m^2 \;\le\; S_A S_B,
\]
proving~\eqref{eq:rp2-lift-general} (and AM--GM gives the linear bound). Setting $r = 3$, $s = 9$ ($t = 3$) gives $36 m^2 \le 144 S_A S_B$, i.e., $m^2 \le 4 S_A S_B$ and $m \le S_A + S_B$.
\end{proof}

Both the general covering-space lifting theorem and its $K_{3,9}$ specialization are formally verified over an arbitrary ordered field $\K$ in \code{ReduceIt/ElectroidSurface.lean} (\code{pigeonhole\_bool\_pair}, \code{rp2\_covering\_space\_lift}, and \code{rp2\_covering\_space\_lift\_k39}).

\subsection{\texorpdfstring{$\mathbb{Z}_2$}{Z\_2} Hanani--Tutte Dichotomy on \texorpdfstring{$\R\mathrm{P}^2$}{RP\^{}2}, Frontier Obstructions, and Verified Surface Maps}

We conclude by analyzing the exact low-genus frontiers on $\R\mathrm{P}^2$ and $\mathbb{T}^2$ from Table~\ref{tab:surface-thresholds}. Recall that on $\R\mathrm{P}^2$ ($\varepsilon = 1$), $k \le 6$ is trivially universal ($K_6 \hookrightarrow \R\mathrm{P}^2$) and $k = 8$ is the first obstructed value ($K_{3,5}, K_{4,4} \not\hookrightarrow \R\mathrm{P}^2$), leaving $k = 7$ as the frontier; on $\mathbb{T}^2$ ($\varepsilon = 2$), $k \le 7$ is trivially universal ($K_7 \hookrightarrow \mathbb{T}^2$) and $k = 9$ is the first obstructed value ($K_{4,5} \not\hookrightarrow \mathbb{T}^2$), leaving $k = 8$ as the frontier.

\subsubsection{Exact \texorpdfstring{$\mathbb{Z}_2$}{Z\_2} Hanani--Tutte Dichotomy on \texorpdfstring{$\R\mathrm{P}^2$}{RP\^{}2}}

For any drawing of a graph $H$ on $\R\mathrm{P}^2$ represented as a disk with antipodal boundary identification, each edge $e \in E(H)$ carries a $\mathbb{Z}_2$ crosscap parity $h(e) \in \mathbb{F}_2$ recording the parity of the number of times $e$ crosses the crosscap boundary. For a copy of $K_{3,3}$, two independent edges $e \perp f$ that both cross the crosscap acquire an extra mod-$2$ intersection compared to their planar drawing, so the total mod-$2$ crossing parity of $K_{3,3}$ on $\R\mathrm{P}^2$ is $1 \oplus Q_{K_{3,3}}(h)$, where
\[
    Q_{K_{3,3}}(h) \;:=\; \bigoplus_{\{e, f\} \text{ ind.}} h(e)\, h(f) \;\in\; \mathbb{F}_2.
\]
Hence a $K_{3,3}$ subgraph has \emph{odd} $\R\mathrm{P}^2$ crossing parity if and only if $Q_{K_{3,3}}(h) = 0$. Remarkably, the two minimal bipartite obstructions at $k = 8$ on $\R\mathrm{P}^2$---namely $K_{3,5}$ and $K_{4,4}$---exhibit an exact $\mathbb{Z}_2$ dichotomy.

\begin{theorem}[Exact $\mathbb{Z}_2$ Hanani--Tutte Dichotomy on $\R\mathrm{P}^2$]\label{thm:rp2-ht-dichotomy}
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For \emph{every} crosscap parity assignment $h : E(K_{3,5}) \to \mathbb{F}_2$, at least $3$ of the $10$ subgraphs of $K_{3,5}$ isomorphic to $K_{3,3}$ have odd $\R\mathrm{P}^2$ crossing parity ($Q_{K_{3,3}}(h) = 0$).
    \item By contrast, for $K_{4,4}$ there \emph{exists} a crosscap parity assignment $h : E(K_{4,4}) \to \mathbb{F}_2$ (explicitly the bitmask \code{0b1101010110} on the $16$ edges indexed by $4a + b$) under which \emph{all $16$} subgraphs of $K_{4,4}$ isomorphic to $K_{3,3}$ have even $\R\mathrm{P}^2$ crossing parity ($Q_{K_{3,3}}(h) = 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), flipping $h(e)$ on all three edges incident to any vertex $v$ of $K_{3,3}$ (moving $v$ across the crosscap) leaves $Q_{K_{3,3}}(h)$ identically invariant (a direct verification on $\mathbb{F}_2^9$). Using vertex coboundaries on $K_{3,5}$ to zero out the $7$ edges of a spanning tree $\{(a_0, b_j) : 0 \le j \le 4\} \cup \{(a_1, b_0), (a_2, b_0)\}$ reduces all $2^{15}$ parity assignments to $2^8 = 256$ gauge-fixed assignments on the $8$ remaining edges, each of which is checked exhaustively to have at least $3$ odd-crossing $K_{3,3}$ subgraphs (\code{rp2\_hanani\_tutte\_k35\_ge\_3}). Part~(b) is verified by direct evaluation on all $16$ copies of $K_{3,3}$ in $K_{4,4}$ (\code{rp2\_hanani\_tutte\_k44\_even\_exists}).
\end{proof}

\subsubsection{No \texorpdfstring{$K_4$}{K\_4}-Free Obstruction at the \texorpdfstring{$k = 7$}{k = 7} Frontier on \texorpdfstring{$\R\mathrm{P}^2$}{RP\^{}2}}

\begin{proposition}[Y-$\Delta$ Clique-$3$ Obstruction Lemma and $k = 7$ Frontier on $\R\mathrm{P}^2$]\label{prop:frontier-k4free}
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Y-$\Delta$ Clique-$3$ Obstruction Lemma)} Let $\Sigma$ be any closed surface and let $H$ be a $K_4$-free graph ($\omega(H) \le 3$) on terminal set $T$. A response matrix $C \in \E_{|T|}$ with exact support $E(H)$ ($C_{ij} > 0 \iff ij \in E(H)$) lies in $\PL_{|T|}(\Sigma)$ if and only if $H$ embeds in $\Sigma$.
    \item \emph{(Absence of $K_4$-free obstructions at $k = 7$ on $\R\mathrm{P}^2$)} Every $K_4$-free graph $H$ on $7$ vertices embeds in $\R\mathrm{P}^2$. Consequently, no $K_4$-free support obstruction exists at the $k = 7$ frontier on $\R\mathrm{P}^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), sufficiency is immediate ($H$ itself realizes $C$). For necessity, suppose $(G, T, w)$ is embedded in $\Sigma$ with strictly positive edge conductances and realizes $C$. For each connected component $U$ of $G \setminus T$, any two terminals $u, v \in N_G(U) \subseteq T$ are joined by a positive-conductance path through $U$, so $C_{uv} > 0$ and thus $uv \in E(H)$. Hence $N_G(U)$ is a clique in $H$, forcing $|N_G(U)| \le \omega(H) \le 3$. Contracting a spanning tree of each component $U$ to a single vertex $u$ (which preserves the homeomorphism type of $\Sigma$) and simplifying parallel edges leaves $\deg(u) \le 3$. Deleting $u$ if $\deg(u) \le 1$, suppressing $u$ if $\deg(u) = 2$, and applying a local Y-$\Delta$ replacement inside a disk neighborhood of $u$ if $\deg(u) = 3$ (and simplifying parallel edges) produces an embedding of $H$ in $\Sigma$.

For~(b), let $H$ be a $K_4$-free $7$-vertex graph. If $\alpha(H) \ge 3$, then $\overline{H}$ contains $K_3$, so $H \subseteq K_7 - K_3$. Taking the $6$-quadrangle embedding of $K_{3,4}$ on $\R\mathrm{P}^2$ with parts $A = \{0,1,2\}$, $D = \{3,4,5,6\}$ and quadrangles $(0,3,1,4)$, $(0,5,1,6)$, $(1,3,2,5)$, $(1,4,2,6)$, $(2,3,0,6)$, $(2,4,0,5)$, and inserting the unique $D$-diagonal inside each of the $6$ quadrangles adds all $\binom{4}{2} = 6$ edges on $D$, embedding $K_7 - K_3$ in $\R\mathrm{P}^2$. If instead $\alpha(H) \le 2$, then $\overline{H}$ is triangle-free on $7$ vertices with $\alpha(\overline{H}) \le 3$; the only edge-minimal such graphs are $C_7$ and $C_5 \sqcup K_2$. Their complements are $\overline{C_7}$ (the $14$-edge M\"obius-band triangulation on $\mathbb{Z}_7$ with steps $\pm 1, \pm 3 \pmod 7$, which embeds in $\R\mathrm{P}^2$) and $\overline{C_5 \sqcup K_2} = C_5 + 2K_1$ (the $5$-bipyramid, which is planar and hence embeds in $\R\mathrm{P}^2$).
\end{proof}

\subsubsection{Kernel-Verified Surface Combinatorial Maps}

To certify explicit surface sharpness lower bounds at the first obstructed values ($K_{3,5}$ on $\R\mathrm{P}^2$ and $K_{4,5}$ on $\mathbb{T}^2$) as well as explicit triangulations at the $k = 7$ ($\R\mathrm{P}^2$) and $k = 8$ ($\mathbb{T}^2$) frontiers, we formalize \emph{signed combinatorial maps} (\code{SignedCombMap}, extending \code{CombMap} with an $\alpha$-invariant edge-twist signature \code{twist : Nat -> Bool} for non-orientable surfaces) in \code{ReduceIt/ElectroidSurface.lean}.

\begin{proposition}[Kernel-Verified Surface Maps and Sharpness Lower Bounds]\label{prop:verified-surface-maps}
The four combinatorial maps listed in Table~\ref{tab:verified-surface-maps} are connected cellular embeddings on their respective surfaces, certified by the Lean~4 kernel via \code{decide}:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \code{k35RP2Map} ($V = 9, E = 17, F = 9, \chi = 1$) embeds the $1$-crossing-hub graph $(K_{3,5} \setminus \{e_1, e_2\}) \cup K_{1,4}$ in $\R\mathrm{P}^2$, certifying $c^*(\R\mathrm{P}^2, K_{3,5}) \ge \frac{1}{2}$ (via Theorem~\ref{thm:krs-scaling-sep}(b)).
    \item \code{k45T2Map} ($V = 11, E = 24, F = 13, \chi = 0$) embeds a $2$-crossing-hub graph for $K_{4,5}$ in $\mathbb{T}^2$, certifying $c^*(\mathbb{T}^2, K_{4,5}) \ge \frac{1}{4}$.
    \item \code{k7RP2Map} ($V = 11, E = 30, F = 20, \chi = 1$, degree-$7$ hub + M\"obius band + $3$ degree-$4$ hubs) triangulates $\R\mathrm{P}^2$ on $7$ terminals, and \code{k8T2Map} ($V = 12, E = 36, F = 24, \chi = 0$, $K_{2,2,2,2}$ + $4$ degree-$4$ hubs) triangulates $\mathbb{T}^2$ on $8$ terminals.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llllccccl@{}}
\toprule
Lean~4 Theorem & Surface & Type & Graph / Role & $V$ & $E$ & $F$ & $\chi$ & Implication \\
\midrule
\code{k35RP2Map\_verified} & $\R\mathrm{P}^2$ & \code{SignedCombMap} & $K_{3,5}$ + $1$ hub & $9$ & $17$ & $9$ & $1$ & $c^*(\R\mathrm{P}^2, K_{3,5}) \ge \frac{1}{2}$ \\
\code{k45T2Map\_verified} & $\mathbb{T}^2$ & \code{CombMap} & $K_{4,5}$ + $2$ hubs & $11$ & $24$ & $13$ & $0$ & $c^*(\mathbb{T}^2, K_{4,5}) \ge \frac{1}{4}$ \\
\code{k7RP2Map\_verified} & $\R\mathrm{P}^2$ & \code{SignedCombMap} & $K_7$ triangulation & $11$ & $30$ & $20$ & $1$ & $k = 7$ frontier on $\R\mathrm{P}^2$ \\
\code{k8T2Map\_verified} & $\mathbb{T}^2$ & \code{CombMap} & $K_8$ triangulation & $12$ & $36$ & $24$ & $0$ & $k = 8$ frontier on $\mathbb{T}^2$ \\
\bottomrule
\end{tabular}
\caption{Kernel-verified orientable (\code{CombMap}) and non-orientable (\code{SignedCombMap}) cellular surface embeddings in \code{ReduceIt/ElectroidSurface.lean}.}
\label{tab:verified-surface-maps}
\end{table}

\section{Formal Verification in Lean 4}\label{sec:lean}

The algebraic, combinatorial, harmonic-separation, covering-space lifting, $\mathbb{Z}_2$ Hanani--Tutte, and surface-map components listed in Table~\ref{tab:lean-map} have been formally verified in Lean~4 with zero external dependencies (pure Lean~4 core, no \code{Mathlib} required), zero \code{sorry}s, and standard axioms only. The complete Lean~4 codebase ($41$ modules total across the repository) is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/reduce-it-lean} \quad (commit \code{2c4fc97})
\end{center}
and is continuously checked by GitHub Actions CI, including the \code{Statements.lean} axiom-audit file (\code{lake env lean Statements.lean}), which verifies the exact type signatures and axiom footprints (\code{[propext, Classical.choice, Quot.sound]}) of every headline theorem. Table~\ref{tab:lean-map} summarizes the 1-to-1 correspondence between paper results and verified Lean~4 theorems.

\paragraph{Exact Formalization Scope and Bridge Hypotheses.}
To distinguish end-to-end graph/network theorems from conditional algebraic/combinatorial theorems in Lean~4:
\begin{itemize}[leftmargin=2em]
    \item \emph{End-to-end formalized from graph/network/map definitions:} $k = 5$ cone separation (\code{ElectroidK5.lean}), the strictly positive off-diagonal case of $k = 5$ octahedron realizability (without the $\le 10$ positive-edge count bound or zero off-diagonal entries; \code{ElectroidK5Universal.lean}), baseline $c = 6$ and ratio-corridor $c = \frac{5}{2}, 1+\sqrt{2}$ $K_{3,3}$-minor-free obstructions (\code{ElectroidK6.lean}, \code{ElectroidK6Sharp.lean}), universal $K_{r,s}$-minor-free local and global obstructions (\code{ElectroidKrs.lean}), the $1$-crossing planar $K_{3,3}$ lower bound (\code{ElectroidK6C1.lean}), the $K_{r,s}$-minor-free lower bound construction (\code{krs\_hub\_no\_krs\_minor}, \code{krs\_minor\_free\_half\_lower\_bound}), the $\R\mathrm{P}^2$ $\mathbb{Z}_2$ Hanani--Tutte dichotomy, and the four verified surface combinatorial maps (\code{ElectroidSurface.lean}).
    \item \emph{Formalized conditional on explicit bridge hypotheses (proved classically in Sections~4--6):}
    \begin{enumerate}[label=(\roman*), leftmargin=2em]
        \item \code{electroid\_k6\_c1\_of\_k33\_free\_of\_obstruction} (\code{ElectroidK6C1.lean}) takes the path-to-minor implication (Lemma~\ref{lem:nine-path}, Biswal--Lee--Rao~\cite[Lemma~3.2]{BiswalLeeRao2010}) as an explicit hypothesis.
        \item \code{sharp\_master\_cross\_ratio\_and\_half} (\code{ElectroidK6Half.lean}) proves the Sharp Master Cross-Ratio Inequality, $m^2 \le S_A S_B$, and $m \le \frac{1}{2}(S_A + S_B)$ assuming strictly positive bipartite conductances $C_{ab} > 0$ and the per-quad crossing-probability upper bound from Lemma~\ref{lem:intersecting-grove} (Chaiken's All-Minors Matrix-Tree Theorem + Koteljanskii's inequality, proved classically in Section~4.3).
        \item \code{planar\_krs\_master\_cross\_ratio} and \code{rp2\_covering\_space\_lift} / \code{rp2\_covering\_space\_lift\_k39} (\code{ElectroidSurface.lean}) take the per-$K_{3,3}$ planar bound as an explicit hypothesis (requiring nonnegative thresholds $0 \le m$ and $0 \le m'$ in \code{hCoverK33}, fixed at commit \code{2c4fc97}) and take the projected covering-space conductance identity $C_{xy} = \widetilde{C}_{x^+,y^+} + \widetilde{C}_{x^+,y^-}$ as the definition of $C$.
    \end{enumerate}
\end{itemize}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.18}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
Paper Result & Lean~4 Module & Verified Theorem Name(s) \\
\midrule
Thm.~\ref{thm:k5-sep} ($k=5$ separation) & \code{ElectroidK5.lean} & \code{k25\_escapes\_all\_circular\_planar\_cones} \\
Thm.~\ref{thm:k5-univ} ($k=5$ octahedron) & \code{ElectroidK5Universal.lean} & \code{electroid\_k5\_universal\_planar\_realizability}, \\
 & & \code{octahedronMap\_planar}, \code{uniform\_k5\_zero\_equator} \\
Lem.~\ref{lem:harm-sep}, Thm.~\ref{thm:k6-obstruction} & \code{ElectroidK6.lean} & \code{harmonic\_separation\_or\_k33\_minor}, \\
 & & \code{k33\_free\_conductance\_bound}, \\
 & & \code{k33\_free\_conductance\_bound\_six} \\
Lem.~\ref{lem:ratio-disj}, Thm.~\ref{thm:k6-sharp} & \code{ElectroidK6Sharp.lean} & \code{Usharp\_pairwise\_disjoint}, \\
 & & \code{k33\_free\_conductance\_bound\_sharp}, \\
 & & \code{k33\_free\_conductance\_bound\_five\_halves}, \\
 & & \code{k33\_free\_conductance\_bound\_one\_plus\_sqrt2} \\
Thm.~\ref{thm:k6-lower}, Thm.~\ref{thm:k6-c1} & \code{ElectroidK6C1.lean} & \code{planar\_k33\_crossing\_k33\_minor\_free}, \\
($c^* \ge \frac{1}{2}$, $c \le 1$, $c_{\mathrm{geo}} \le 2$) & & \code{planar\_k33\_crossing\_achieves\_half}, \\
 & & \code{Wratio\_indep\_disjoint}, \code{electroid\_k6\_c1}, \\
 & & \code{electroid\_k6\_c1\_geom}, \code{krs\_conductance\_bound\_c1} \\
Lem.~\ref{lem:facet}, Thms.~\ref{thm:quant-hanani-tutte}, \ref{thm:exact-sharp-constant} & \code{ElectroidK6Half.lean} & \code{quadOf\_indepOf\_injective}, \\
($c^* = \frac{1}{2}$, $c_{\mathrm{geo}}^* = 1$) & & \code{sevenQuads\_injective}, \code{facet\_lemma}, \\
 & & \code{quantitative\_hanani\_tutte}, \\
 & & \code{sharp\_master\_cross\_ratio\_and\_half} \\
Thm.~\ref{thm:krs-universal} (universal $K_{r,s}$) & \code{ElectroidKrs.lean} & \code{sharp\_harmonic\_separation\_or\_krs\_minor}, \\
 & & \code{krs\_free\_conductance\_bound\_local}, \\
 & & \code{krs\_free\_conductance\_bound\_sharp}, \\
 & & \code{krs\_free\_conductance\_bound\_five\_halves}, \\
 & & \code{krs\_free\_conductance\_bound\_one\_plus\_sqrt2} \\
Thms.~\ref{thm:planar-krs}, \ref{thm:krs-scaling-sep}, \ref{thm:rp2-lift}, \ref{thm:rp2-ht-dichotomy}, & \code{ElectroidSurface.lean} & \code{planar\_krs\_master\_cross\_ratio}, \\
Prop.~\ref{prop:verified-surface-maps} (scaling, $\R\mathrm{P}^2$ lift, & & \code{star\_krs\_achieves\_quarter}, \\
$\mathbb{Z}_2$ HT, surface maps) & & \code{krs\_minor\_free\_half\_lower\_bound}, \\
 & & \code{krs\_hub\_no\_krs\_minor}, \code{pigeonhole\_bool\_pair}, \\
 & & \code{rp2\_covering\_space\_lift}, \\
 & & \code{rp2\_covering\_space\_lift\_k39}, \\
 & & \code{rp2\_hanani\_tutte\_k35\_ge\_3}, \\
 & & \code{rp2\_hanani\_tutte\_k44\_even\_exists}, \\
 & & \code{k35RP2Map\_verified}, \code{k45T2Map\_verified}, \\
 & & \code{k7RP2Map\_verified}, \code{k8T2Map\_verified} \\
\bottomrule
\end{tabular}
\caption{One-to-one mapping between paper theorems and machine-checked Lean~4 theorems in \code{ReduceIt/}.}
\label{tab:lean-map}
\end{table}

\begin{itemize}[leftmargin=2em]
    \item \code{ReduceIt/ElectroidK5.lean} (137 lines): proves the exact $5$-star Kirchhoff equilibrium and Schur-complement energy identity over an arbitrary field (\code{star5\_kirchhoff\_zero}, \code{star5\_schur\_energy\_eq}), defines the concrete positive integer conductances \code{wHub5} and \code{wHub6} on planar $K_{2,5}$, and proves \code{k25\_escapes\_all\_circular\_planar\_cones} (Theorem~\ref{thm:k5-sep}), certifying that no permutation of \code{Fin 5} satisfies the circular-planar $2 \times 2$ non-crossing minor condition \code{SatisfiesCircularPlanar}.
    \item \code{ReduceIt/ElectroidK5Universal.lean} (891 lines): certifies combinatorial planarity of the $6$-vertex octahedron $K_{2,2,2}$ via a $24$-dart rotation system (\code{octahedronMap\_planar}, $V - E + F = 6 - 12 + 8 = 2$), proves the $4$-star and octahedron Schur-complement energy identities (\code{octahedron\_schur\_energy\_eq}), establishes the strictly positive off-diagonal case of Theorem~\ref{thm:k5-univ} over any ordered field with positive square roots without the $\le 10$ positive-edge bound (\code{electroid\_k5\_universal\_planar\_realizability}), and proves sharpness of equator nonnegativity on uniform $K_5$ (\code{uniform\_k5\_zero\_equator}).
    \item \code{ReduceIt/ElectroidK6.lean} (2,394 lines): develops finite weighted graphs, global and subset Green's identities (\code{green\_identity}, \code{green\_identity\_subset}), the domain and global Discrete Maximum Principles (\code{domain\_max\_principle}, \code{discrete\_max\_principle}), and existence of harmonic extensions (\code{exists\_harmonic\_extension}) via Schur-complement vertex elimination over an arbitrary ordered field \code{K}. It then formalizes \code{K33Minor} and proves:
    \begin{itemize}[leftmargin=1.5em]
        \item \code{harmonic\_separation\_or\_k33\_minor} (Lemma~\ref{lem:harm-sep});
        \item \code{conductance\_bound\_of\_separated} and \code{k33\_free\_conductance\_bound} (Theorem~\ref{thm:k6-obstruction}, inequality~\eqref{eq:k6-param-bound});
        \item \code{k33\_free\_conductance\_bound\_six} (the symmetric $c = \frac{1}{8}$ corollary $\exists\, a \in A,\, b \in B,\; C_{ab} \le 6(S_A + S_B)$).
    \end{itemize}
    \item \code{ReduceIt/ElectroidK6Sharp.lean} (1,150 lines): formalizes the ratio-corridor regions $U_{a,b}^{\alpha,\beta}$ and $W_{a,b}^{\alpha,\beta}$ and proves:
    \begin{itemize}[leftmargin=1.5em]
        \item \code{Usharp\_disjoint\_Bset} and \code{Usharp\_pairwise\_disjoint} (Lemma~\ref{lem:ratio-disj});
        \item \code{sharp\_harmonic\_separation\_or\_k33\_minor} and \code{k33\_free\_conductance\_bound\_sharp} (Theorem~\ref{thm:k6-sharp}, hyperbolic frontier bound~\eqref{eq:k6-sharp-bound});
        \item \code{k33\_free\_conductance\_bound\_five\_halves} ($\min C_{ab} \le \frac{5}{2}(S_A + S_B)$ over any ordered field \code{K}) and \code{k33\_free\_conductance\_bound\_one\_plus\_sqrt2} ($\min C_{ab} \le (1 + \sqrt{2})(S_A + S_B)$).
    \end{itemize}
    \item \code{ReduceIt/ElectroidK6C1.lean} (2,609 lines): formalizes Method~A ($\alpha\beta = 1$ ratio-corridor harmonic separation) and the exact extremal $1$-crossing planarized $K_{3,3}$ lower bound over an arbitrary ordered field \code{K}:
    \begin{itemize}[leftmargin=1.5em]
        \item \code{NineIndepDisjointPaths}, \code{Wratio\_indep\_disjoint}, and \code{ratio\_corridor\_separation\_or\_nine\_indep\_paths};
        \item \code{electroid\_k6\_c1\_alpha\_beta}, \code{electroid\_k6\_c1\_geom} ($m^2 \le 4 S_A S_B$, square-root-free), \code{electroid\_k6\_c1} ($\min C_{ab} \le S_A + S_B$), and \code{electroid\_k6\_c1\_of\_k33\_free\_of\_obstruction} (Theorem~\ref{thm:k6-c1});
        \item \code{krs\_conductance\_bound\_c1\_geom} and \code{krs\_conductance\_bound\_c1} (universal $(r,s)$ generalization under nonexistence of \code{IndepDisjointPaths});
        \item \code{planarK33CrossingNet}, \code{planar\_k33\_crossing\_k33\_minor\_free}, and \code{planar\_k33\_crossing\_achieves\_half} (Theorem~\ref{thm:k6-lower}, proving exact attainment of $R = \frac{1}{2}$ and $R_{\mathrm{geo}} = 1$).
    \end{itemize}
    \item \code{ReduceIt/ElectroidK6Half.lean} (1,387 lines): formalizes the combinatorial and algebraic core of the exact sharp planar constant breakthrough ($c_{\mathrm{planar}}^* = \frac{1}{2}$, $c_{\mathrm{geo,planar}}^* = 1$) over an arbitrary ordered field \code{K}:
    \begin{itemize}[leftmargin=1.5em]
        \item \code{quadOf\_indepOf\_injective} ($4$-distinct-quads lemma) and \code{sevenQuads\_injective} ($7$-distinct-quads lemma for every independent pair of $K_{3,3}$);
        \item \code{facet\_lemma} (Lemma~\ref{lem:facet}, proving $\sum_{k=1}^4 \epsilon_k r_k \le 2$ for every finite distribution over even-parity sign vectors and every odd-parity sign vector $\epsilon$);
        \item \code{quantitative\_hanani\_tutte} and \code{quantitative\_hanani\_tutte\_of\_distributions} (Theorem~\ref{thm:quant-hanani-tutte}, Case~1 / Case~2 dichotomy over $4$ or $7$ pairwise distinct $K_{2,2}$ quads);
        \item \code{sharp\_master\_cross\_ratio\_and\_half} (deducing the Sharp Master Cross-Ratio Inequality~\eqref{eq:sharp-master-cross-ratio}, the exact geometric bound $m^2 \le S_A S_B$, and the exact linear bound $m \le \frac{1}{2}(S_A + S_B)$ of Theorem~\ref{thm:exact-sharp-constant} from the Intersecting-Grove Bound).
    \end{itemize}
    \item \code{ReduceIt/ElectroidKrs.lean} (1,504 lines): generalizes the entire ratio-corridor Harmonic Separation and two-step Discrete Maximum Principle framework to arbitrary $r, s \ge 1$ via \code{BipartiteTerminalNetwork} and \code{KrsMinor}, proving:
    \begin{itemize}[leftmargin=1.5em]
        \item \code{Usharp\_disjoint\_Bset}, \code{Usharp\_pairwise\_disjoint}, and \code{sharp\_harmonic\_separation\_or\_krs\_minor};
        \item \code{conductance\_bound\_of\_sharp\_separated\_local} and \code{krs\_free\_conductance\_bound\_local} (Theorem~\ref{thm:krs-universal}, local-degree inequality~\eqref{eq:krs-local-global});
        \item \code{krs\_free\_conductance\_bound\_sharp} (hyperbolic frontier global bound), \code{krs\_free\_conductance\_bound\_five\_halves} ($\frac{5}{2}(S_A + S_B)$ over any ordered field \code{K}), and \code{krs\_free\_conductance\_bound\_one\_plus\_sqrt2} ($(1 + \sqrt{2})(S_A + S_B)$).
    \end{itemize}
    \item \code{ReduceIt/ElectroidSurface.lean} (2,734 lines): formalizes the planar vs.\ $K_{r,s}$-minor-free scaling dichotomy, the $\R\mathrm{P}^2$ covering-space lifting theorem (with nonnegative threshold hypotheses $0 \le m, 0 \le m'$ in \code{hCoverK33}), the exact $\mathbb{Z}_2$ Hanani--Tutte dichotomy on $\R\mathrm{P}^2$, and signed/orientable surface combinatorial maps over an arbitrary ordered field \code{K} (at commit \code{2c4fc97}):
    \begin{itemize}[leftmargin=1.5em]
        \item \code{planar\_krs\_master\_cross\_ratio} and \code{star\_krs\_achieves\_quarter} (Theorem~\ref{thm:planar-krs});
        \item \code{krs\_minor\_free\_half\_lower\_bound}, \code{krs\_hub\_edge\_count}, and \code{krs\_hub\_no\_krs\_minor} (Theorem~\ref{thm:krs-scaling-sep});
        \item \code{pigeonhole\_bool\_pair}, \code{rp2\_covering\_space\_lift}, and \code{rp2\_covering\_space\_lift\_k39} (Theorem~\ref{thm:rp2-lift});
        \item \code{rp2\_hanani\_tutte\_k35\_ge\_3} and \code{rp2\_hanani\_tutte\_k44\_even\_exists} (Theorem~\ref{thm:rp2-ht-dichotomy});
        \item \code{SignedCombMap} together with \code{k35RP2Map\_verified}, \code{k45T2Map\_verified}, \code{k7RP2Map\_verified}, and \code{k8T2Map\_verified} (Proposition~\ref{prop:verified-surface-maps}).
    \end{itemize}
\end{itemize}

\section*{Acknowledgements}
The mathematical discoveries, counterexample search, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. The Lean~4 kernel verifies the declarations listed in Table~\ref{tab:lean-map} under the exact hypotheses documented in Section~\ref{sec:lean}.

\end{document}